\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=237mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[A logarithmic descent for cyclotomic squares]{A logarithmic descent for cyclotomic squares\\ and the index 19 equations of Shi and Yang}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.logarithmic-descent-cyclotomic-squares}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={A logarithmic descent for cyclotomic squares and the index 19 equations of Shi and Yang},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, VIII}}
\begin{document}
\begin{abstract}
For a prime $r\equiv3\pmod4$ we study the rational points of
$r y^2=\Phi_r(x)$, where $\Phi_r$ is the $r$th cyclotomic polynomial.
A quotient of genus $(r-3)/4$ allows two binary computations on the same
local divisor classes. One records the Kummer image, constrained globally
by real signatures of circular units. The other records the reduction of
the abelian logarithm. Their joint image excludes the tangent at infinity.
A separate Hilbert reciprocity argument forces $x\equiv1\pmod4$
for every prime $r\ge5$, including $r\equiv1\pmod4$, and
$x\equiv1\pmod8$ for $r\equiv3\pmod4$. A single trace
pairing suffices for the tangent obstruction at $19$.
Two quotients give the complete list $(1,\pm1)$ over every cubic
number field for $80$ prime indices from $19$ to $1023$.
Quadratic points with irrational $x$ must be imaginary quadratic
and satisfy one of two reciprocal symmetries. We also determine
the rational points on the second quotient for $78$ indices.
The proofs use finite-field calculations, odd moments of parameters
in the two residue discs and projection away from a known logarithm.
At $991$ we obtain the same two points in odd degrees through $463$
when every dyadic residue field is $\mathbb F_2$.
This excludes both normalized index 19 squares in the classification
of finite simple $C_{pp}$-groups. The descent is independent of Beal's
conjecture. Separately, a conditional small-multiplicity estimate from the
height method for Beal excludes the higher powers, with either sign, at
every prime index at least $13$. We identify the residual equations explicitly.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, VIII}{A logarithmic descent for cyclotomic squares}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
The restriction to exponents at least three in Beal's conjecture
leaves a natural question about squares. In a cyclotomic quotient
a single ramified prime may appear outside the square. We retain
that prime in the equation and exploit the symmetry $x\mapsto1/x$
to reduce the genus of the curve.

Let $\Phi_n$ denote the $n$th cyclotomic polynomial. For an odd
prime $r$ put
\[
 \Phi_r(X)=1+X+\dots+X^{r-1},\qquad
 D_r:\quad r y^2=\Phi_r(x).
\]
We use $D_r(\mathbb Q)$ for the affine rational points. The two points at
infinity on the smooth completion are conjugate over $\mathbb Q(\sqrt r)$.
In Problem 17 of the Leiden workshop~\cite{Leiden}, Ivorra asked whether
$D_r(\mathbb Q)=\{(1,\pm1)\}$ for every prime $r\ge7$, alongside a
question about the untwisted curve $y^2=\Phi_r(x)$. His work
\cite{Ivorra} treats the indices $11,13,17$ by elliptic Chabauty and
discusses an obstacle at $19$. The workshop list includes $7$ among the
known cases.

A second source of the problem is the classification of finite simple
$C_{pp}$-groups. Here $p$ denotes a prime and the centralizer of every
nonidentity $p$-element must be a $p$-group. Shi and Yang
\cite[\S13]{SY} isolate five fixed-index equations. Two are
\begin{equation}\label{fixed}
 \frac{\Phi_{19}(q)}{19}=p^2,\quad q\equiv1\pmod{19},
 \qquad
 \frac{\Phi_{38}(q)}{19}=p^2,\quad q\equiv-1\pmod{19},
\end{equation}
where $q$ is a prime power. The variable-index equations also involve
the two central quotients $\Phi_r(\pm q)/r$. Here and throughout,
a prime power $q$ means $q=p_0^a$ for a prime $p_0$ and $a\ge1$.

\subsection{Main results}
There is a uniform restriction before any rank calculation.
By Theorem~\ref{dyadic} a point of $D_r$ has $x\equiv1\pmod4$
for every prime $r\ge5$, with modulus eight for $r\equiv3\pmod4$.
In particular its numerator and denominator are both odd.
This applies even at primes failing either preliminary test below.
It is independent of all signature and class number conditions.
Theorem~\ref{onepair} then gives a smaller certificate on the
remaining disc. We work it out by hand at $19$.
The descent gives a finite test at each prime. Among the primes
$7\le r<1024$ congruent to three modulo four, the following set
$\mathcal R$ passes that test. We relax these conditions in Section~\ref{sec:companion}.
\begin{align*}
 &7,11,19,23,47,59,67,71,79,83,103,107,131,139,\\
 &167,179,191,199,211,227,263,271,347,359,367,379,383,\\
 &419,443,467,479,487,503,523,563,587,599,619,647,719,\\
 &743,787,823,839,859,863,887,907,947,983,991,1019.
\end{align*}
\begin{theorem}\label{main}
For each $r\in\mathcal R$, $D_r(\mathbb Q)=\{(1,1),(1,-1)\}$.
In particular neither equation in~\eqref{fixed} has a solution, even if
$q>1$ is an arbitrary rational number and the right hand side is an
arbitrary rational square.
\end{theorem}
The proof uses the finite calculations described below, with no height
estimate. A consequence for two independent bases is worth recording.
\begin{corollary}\label{binary}
If $r\in\mathcal R$, $A,B\in\mathbb Z$, $B\ne0$ and $A\ne B$, then
\[
       \frac{A^r-B^r}{r(A-B)}
\]
is not a rational square. This includes bases of opposite signs.
\end{corollary}
Theorem~\ref{th:cubic} extends the calculation at $19$ to
all cubic number fields, and gives a common criterion at another
$49$ indices. In particular the exclusions in~\eqref{fixed}
hold with $q\ne\pm1$ over any cubic number field, with the right
sides allowed to be squares in the same field. This extension
uses no repunit estimate. Theorem~\ref{th:two} removes the
residue restrictions and treats all $80$ primes in the range
$19\le r<1024$, $r\equiv3\bmod4$, except $163,491,547,607,827$
(the count $80$ is after exclusions).
Theorem~\ref{th:oddfields} gives additional degree ranges when the
splitting of two is specified. In a different direction,
Proposition~\ref{p:degree} below gives a conditional obstruction
for large indices and algebraic parameters of growing degree.

\subsection{Scope of the conditional statements}
Theorem~\ref{main}, Corollaries~\ref{binary} and~\ref{ternary}
and the entire descent in Sections~2--5 require no OpenAI result.
The proposed proof of Beal's conjecture~\cite{Beal} motivates a
separate question about higher powers. Beal's assertion concerns
three powers of exponents at least three. We do not use that
assertion as an input. The documentation~\cite{Lean} describes a
different Lean proof of Beal and its equal-exponent consequence.
We make no inference from it to either of the following inputs.

For the higher-power argument we take only the following
specialization of Article~III~\cite[Theorem~1.1]{III}.
\begin{hypothesis}[Small multiplicities]\label{H}
For any prime $r\ge13$ and coprime integers $A,B$ with
$0<|B|<A$, some prime $\ell\nmid AB$ satisfies
\[
 \operatorname{ord}_\ell(A/B)=r,\qquad
 v_\ell(A^r-B^r)\in\{1,2\}.
\]
The first expression denotes the multiplicative order of $AB^{-1}$
in $\mathbb F_\ell^\times$ and $v_\ell$ denotes the exponent of $\ell$
in an integer.
\end{hypothesis}
Let $\varphi$ be Euler's totient. For $r\ge13$ prime one has
$\varphi(r)/r=1-1/r>10/11$. Thus the exact-order clause of
Article~III applies with $n=r$, $a=A$ and $y=B$. Its hypothesis
$\mathcal D$ uses the single-mark comparison and scalar estimate
of~\cite[(4.3)--(4.4)]{Beal}, based on the spectral inequalities
of~\cite[Theorem~3.3]{Spectral}, together with the mean-height
identity and the local rules of
\cite[Lemmas~3.2, 4.1--4.2, 5.1--5.3, 6.1, 6.3--6.4]{Beal}.
These rules are needed at nonrational dihedral marks even if
the distinguished term is not smallest. We use the resulting multiplicity assertion, which
we have stated separately so that its role is explicit.

For the linear case of equation~(10) in~\cite{SY} only, we also
assume OpenAI's positive Nagell--Ljunggren classification
\cite[Corollary~8.2]{Beal}. Precisely, for integers $u,v>1$,
$n>2$ and $h\ge2$, the solutions of $(u^n-1)/(u-1)=v^h$ are
$(u,n,v,h)=(3,5,11,2),(7,4,20,2),(18,3,7,3)$.
This classification is used only in the discussion in Section~6.
It is unnecessary for the next theorem.
\begin{theorem}\label{cond}
Assume Hypothesis~\ref{H}. For every $r\in\mathcal P$ as defined in Section~\ref{sec:companion},
every coprime pair $0<|B|<A$ satisfying $r\mid A-B$, and any $m\ge2$,
\[
          \frac{A^r-B^r}{r(A-B)}\ne z^m\qquad (z\in\mathbb Z).
\]
For arbitrary primes $r\ge13$ the same conclusion holds for $m\ge3$.
For every integer $q>1$, the unnormalized value $\Phi_r(-q)$
is not a proper power for any prime $r\ge13$. Here a proper power
is an integer $z^m$ with $z>1$ and $m\ge2$.
\end{theorem}

\subsection*{Relation to earlier and concurrent work}
The cases $7$ and $11$ in our list are checks against
\cite{Leiden,Ivorra}. The other known indices $13$ and $17$
in that comparison lie outside the progression $r\equiv3\pmod4$.
The application at $19$ uses $\Phi_{38}(q)=\Phi_{19}(-q)$,
so both signs come from a single rational-point calculation.
It deals with two of the five fixed-index equations
in~\cite[\S13]{SY}. The companion calculation~\cite{PaperX}
allows several primes above two. Its list of $82$ includes
all $52$ indices of Theorem~\ref{main}. We reproduce the
split argument, including the comparison modulo eight at $31$,
for the extension to cubic fields in Theorem~\ref{th:two}.
There are $82$ distinct rational indices in total. The treatment of squares
here is independent of the higher-power input.

The congruences modulo four have important classical antecedents.
In the notation of Luca and Walsh~\cite[Theorems R1 and R2]{LW},
Rotkiewicz's tests for Lehmer sequences already exclude several
of the cases in Theorem~\ref{dyadic}. For instance, for positive
coprime distinct $A,B$ take $L=(A+B)^2$ and $M=AB$. At an odd
prime the Lehmer term is precisely $\Phi_r(A,B)$. If $A,B$ are
odd then $L\equiv0\bmod4$ and the Jacobi symbol $(L/M)$ equals
one. The tests exclude $r$ times a square for $M\equiv3\bmod4$
and a square for $M\equiv1\bmod4$. If $4\mid AB$ then
$L\equiv1\bmod4$ and $(M/L)=1$, so their first test already
excludes $r$ times a square there. We give a common reciprocity
proof for signed rational parameters, including $v_2(AB)=1$,
and use it together with the logarithmic calculation.

\subsection{Proof strategy and dependencies}
We use Stoll's method of Selmer group Chabauty~\cite{Stoll}. A rational
point maps to a Jacobian on which we compare the Kummer class of a divisor
with its logarithm modulo $2$. A direct construction of local bases avoids
computing generators of the Mordell--Weil group.
Schaefer's odd-degree descent~\cite{Schaefer} and Dummit's
circular-unit criterion~\cite{Dummit} constrain the global Kummer classes through the signs
of their representatives. Locally, the N\'eron mapping property
\cite{BLR} allows us to work with traces of points on smooth residue
discs at two. Comparing the Kummer classes and the logarithms of the
same divisors yields a divisibility criterion. The final step
excludes the tangent direction and a further unit class. In
particular, the argument imposes no bound on the numerator or
denominator of a rational parameter. For higher degrees we take
the trace of the Abel images. At a residue of order three we pass
to a second quotient and project away from a rational logarithm.
Odd moments at zero and infinity control sums even over ramified
extensions. The higher-power assertion
uses Hypothesis~\ref{H} separately.

\section{The quotient and the global descent}
For $x\ne1$, the rational function $x/(x-1)^2$ takes the same
value at $x$ and $1/x$. Pairing the cyclotomic roots in inverse
pairs produces a hyperelliptic equation of odd degree. Its rational
point at infinity supplies a base point for the Abel map, and the
ordering of its real roots will constrain the global square classes.

For the descent fix a prime $r\ge7$ with $r\equiv3\bmod4$.
Write $r=4g+3$, $d=2g+1$, and let $\zeta=\exp(2\pi i/r)$. Put
\[
 K=\mathbb Q(\zeta+\zeta^{-1}),\quad
 \theta_i=-\frac{1}{2-\zeta^i-\zeta^{-i}}\quad(1\le i\le d),
 \quad\theta=\theta_1.
\]
The conjugates are ordered $\theta_1<\cdots<\theta_d$.
The degree of $K$ is $d$. Put
\begin{equation}\label{poly}
 f(U)=\prod_{i=1}^d(U-\theta_i)
      =\frac1r\sum_{j=0}^d\frac{r}{r-j}\binom{r-j}{j}U^j.
\end{equation}
\begin{lemma}\label{quot}
For $x\ne1$ there is a map from $D_r$ to the smooth completion $C$ of
$V^2=f(U)$ given by
\[
             U=\frac{x}{(x-1)^2},\qquad V=\frac{y}{(x-1)^d}.
\]
The curve $C$ has genus $g$ and a unique point $\infty$ above infinity.
The polynomial $f$ is monic and irreducible over $\mathbb Q$. Its
coefficients are integral away from $r$, and all its roots remain
distinct in residue characteristic different from $r$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{quot}]
Pair the roots $\zeta^i,\zeta^{-i}$ in $\Phi_r(x)$. Each pair contributes
$(x-1)^2+(2-\zeta^i-\zeta^{-i})x$, and the product of the linear
coefficients $2-\zeta^i-\zeta^{-i}$ is $\Phi_r(1)=r$. This proves the
map and the product formula. To obtain the sum, put $a=x/(x-1)$ and
$b=-1/(x-1)$. Then $a+b=1$, $ab=-U$ and
$a^r+b^r=\Phi_r(x)/(x-1)^{r-1}$. The recurrence
$L_n=L_{n-1}+U L_{n-2}$ for $L_n=a^n+b^n$, with $L_0=2,L_1=1$,
gives the coefficients in~\eqref{poly} by induction.
Since $\theta$ generates $K$, its conjugates give the minimal polynomial.
Away from $r$, $\zeta$ still has order $r$, and equality of two reduced
traces would make the corresponding powers equal or inverse. The
denominators are units there. The standard odd-degree double cover now
gives the genus and the assertion about infinity.
\end{proof}

Let $J=\operatorname{Jac}(C)$ and $\iota(P)=[P-\infty]$. For
$L=\mathbb Q$ or $\mathbb Q_2$, write $K_L=K\otimes_{\mathbb Q}L$.
Odd-degree two-descent~\cite{Schaefer} gives an injection
\begin{equation}\label{kummer}
 \delta_L:J(L)/2J(L)\longrightarrow K_L^\times/K_L^{\times2}.
\end{equation}
On a point with $V\ne0$ it is represented by $U-\theta$, and on a
trace of a point over a finite extension it is the product over the
embeddings over $L$. We write $\delta$ when the field is clear. Its
norm is a square. Divisors can be moved off infinity and the finite
branch points before applying this description, by weak approximation
on the curve.

\begin{lemma}\label{arith}
Each global class in~\eqref{kummer} has even valuation at every finite
prime of $K$. Its real sign vector is in the binary subspace $S$ generated
by the vectors with a final block of $2j$ minus signs and all remaining
signs positive, for $1\le j\le g$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{arith}]
Consider one point over a number field $E$ with $V\ne0$. In each
component of $E\otimes K$, at any prime away from $r$, either $U$ is
integral or its valuation is negative. In the integral case at most one
of the $U-\theta_i$ has positive valuation. Its valuation is then even
because their product is $V^2$. In the other case all factors have the
same valuation and their number is odd. Again each valuation is even.
The component fields here contain $K$ and hence every $\theta_i$,
since $K/\mathbb Q$ is Galois. Thus the parity conclusion needs
no further extension of those fields. Norms to $K$ preserve even
valuations because each valuation of a norm is a sum of valuations
weighted by residue degrees. At $r$ there is a unique prime
of $K$ and its residue degree is one. The norm to $\mathbb Q$ being a
square gives the assertion there. For a real point the negative signs
form a final block by the order of the roots. Their number is even,
and complex conjugate pairs give only positive products. This proves
the sign constraint for all divisor classes.
\end{proof}

\subsection{Computing the sign constraint}
The preceding lemma controls an ideal and a sign vector.
Passing from these two pieces of information to a square class
requires a condition on the class group. In the first criterion a single signature matrix
of circular units supplies both the required parity and explicit
representatives for the allowed classes.

For $\alpha\in K^\times$, $\operatorname{sgn}(\alpha)$ denotes
the vector of signs in the order $\theta_1,\ldots,\theta_d$, with
negative encoded by $1$ and positive by $0$. The circular units
\[
 e_k=1+\sum_{i=1}^{k}(\zeta^i+\zeta^{-i})
      =\zeta^{-k}\frac{1-\zeta^{2k+1}}{1-\zeta}
      \qquad (1\le k\le d-1)
\]
have sign bit $\lfloor(2k+1)i/r\rfloor\bmod2$ at embedding $i$.
The quotient defining $e_k$ is a unit since the two factors
$1-\zeta^{2k+1}$ and $1-\zeta$ generate the same prime ideal above
$r$ in $\mathbb Q(\zeta)$. The sign follows from the ratios
$\sin((2k+1)i\pi/r)/\sin(i\pi/r)$, with positive denominator.
Replace each $e_k$ of negative norm by $-e_k$, obtaining units $e_k^+$.
Since $d$ is odd, they have positive norm. We use the test
\begin{equation}\label{sign}
 \operatorname{rank}_{\mathbb F_2}
      \{\operatorname{sgn}(e_k^+):1\le k\le d-1\}=d-1.
\end{equation}
Under~\eqref{sign}, adjoining $-1$ gives all signatures using circular
units. By~\cite[Proposition 1, parts (5) and (6)]{Dummit}, $K$ has
odd class number, and its totally positive units are squares. In
particular, any global class of Lemma~\ref{arith} is a unit times a
square. Indeed its ideal is a square of a fractional ideal whose class
has order dividing two. That ideal is principal. Moreover, the unit is
determined modulo squares by its signature. Thus we can bound all
global classes by taking the units with signatures in $S$.

\section{Two coordinates on the local group}
At the prime two we attach two vectors to each local divisor
class. The first records the image of the global descent. The
second records a tangent direction through the abelian logarithm.
The eventual test uses their joint image, so it is essential to
evaluate both on the same basis.

Write $F=f\bmod 2$ and normalize the two-adic valuation by
$v_2(2)=1$, with $v_2(0)=+\infty$. For the first descent assume
\begin{equation}\label{inert}
               F\text{ is irreducible over }\mathbb F_2.
\end{equation}
Since the roots remain distinct and $f$ is monic and integral at $2$,
$K_2=K_{\mathbb Q_2}$ is unramified of degree $d$ with residue field
$\mathfrak k=\mathbb F_2[Z]/(F)$, where $Z$ denotes the reduction of $\theta$.
The group $J(\mathbb Q_2)[2]$ is zero. Indeed it is described by the
Galois-invariant even subsets of the $d$ finite branch points, which
form a single orbit. Since $J(\mathbb Q_2)$ has an open subgroup
isomorphic to $\mathbb Z_2^g$, we obtain
\begin{equation}\label{dim}
 \dim_{\mathbb F_2}J(\mathbb Q_2)/2J(\mathbb Q_2)=g.
\end{equation}
For instance the ratio of the sizes of the cokernel and kernel of
multiplication by two equals $2^g$ on the open subgroup and is one on
the finite quotient.

\subsection{A coordinate from units modulo four}
Reduction modulo two alone loses information on squares of
units. We compare squaring with the unramified Frobenius one
power of two further. The resulting additive coordinate suffices
on the particular subspace of global classes obtained above.

For an element $a$ of the ring of integers in an unramified extension
of $\mathbb Q_2$ with arithmetic Frobenius $\sigma$, put
\[
 D(a)=\frac{a^2-\sigma(a)}2\bmod 2,\qquad
 \lambda(a)=D(a)/\bar a^2\quad\text{if }a\text{ is a unit}.
\]
Bars denote residue classes. These definitions commute with extensions
and embeddings. Direct expansion gives
\begin{equation}\label{rules}
 \begin{aligned}
 D(a+b)&=D(a)+D(b)+\bar a\bar b,\\
 D(ab)&=\bar b^2D(a)+\bar a^2D(b),\qquad
 D(-a)=D(a)+\bar a^2.
 \end{aligned}
\end{equation}
Consequently $\lambda$ is additive on products and vanishes on unit
squares. Every value in the image of the local Kummer map has even
valuation, since its norm is square and the residue degree $d$ is odd.
We may therefore take a unit representative and form
\[
    \kappa=\lambda\circ\delta_{\mathbb Q_2}:
             J(\mathbb Q_2)/2J(\mathbb Q_2)\longrightarrow\mathfrak k .
\]
No assertion that $\lambda$ detects every local square class is needed.

For the global sign constraint let $\varepsilon_j$ be the product of the
$e_k^+$ giving the signature with $2j$ final negative signs, obtained
by solving~\eqref{sign}. Define
\[
       w_j=\lambda(\varepsilon_j),\qquad W=\langle w_1,\ldots,w_g\rangle_{\mathbb F_2}
       \subset\mathfrak k .
\]
To compute the $w_j$, set $S_i=\zeta^i+\zeta^{-i}$ and note that
$D(S_i)=1$, since $S_i^2=S_{2i}+2$. The residues satisfy
$\bar S_0=0$, $\bar S_1=1/Z$ and
$\bar S_{i+1}=\bar S_1\bar S_i+\bar S_{i-1}$. In fact, with $s=\zeta+\zeta^{-1}$
one has $\sigma s=s^2-2$ and $\bar s=1/Z$ since $\theta=1/(s-2)$.
Equations~\eqref{rules} now give all the $w_j$.
If
\begin{equation}\label{wrank}
                      \dim W=g,
\end{equation}
then a rational class mapping to zero under $\kappa$ belongs to
$2J(\mathbb Q)$. In fact its global unit representative has signature
in $S$, on which the map to $W$ is injective by~\eqref{wrank}.
Its trivial signature implies that it is a square, and~\eqref{kummer}
applies over $\mathbb Q$.

\subsection{A uniform reciprocity obstruction at two}\label{sec:recip}
For this subsection alone let $r\ge5$ be \emph{any} odd prime,
$d=(r-1)/2$ and $K=\mathbb Q(\zeta+\zeta^{-1})$. Allow $d$ even and
any splitting of $2$. For $j\not\equiv0\pmod r$ put
$s_j=\zeta^j+\zeta^{-j}$ and $S=\bar s_1$ (temporarily
replacing the notation for the real sign subspace). The $s_j$ are units since
$1+\zeta^{2j}$ has norm $\Phi_r(-1)=1$. In the product
$\mathcal A=\mathcal O_K/2\mathcal O_K$ of finite fields, let
$\mathrm{tr}$ be the sum of the absolute traces. The formula for
$\lambda$ applies componentwise, since all completions at two are
unramified. We use quadratic Hilbert reciprocity, in the product
form recalled in~\cite[\S2.1, equation (3)]{Benois}.

\begin{lemma}\label{hilb}
Suppose $u,v\in K^\times$ have even valuations at every finite prime.
At two remove any even powers of the uniformizer before applying $\lambda$.
Then
\[
 \mathrm{tr}\big(\lambda(u)\lambda(v)\big)
   =\operatorname{sgn}(u)\cdot\operatorname{sgn}(v)
       \quad\text{in }\mathbb F_2 .
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{hilb}]
At odd finite places both elements are units up to squares, hence
their Hilbert symbol is trivial. At infinity the product of the
symbols is $(-1)$ to the power given by the displayed dot product.
At a dyadic place multiply the units by squares to write them as
$1+2a,1+2b$. This is possible by the bijectivity of residue squaring.
Their $\lambda$ values are $\bar a^2,\bar b^2$, by the definition
using Frobenius. The trace of their product equals
$\operatorname{Tr}(\bar a\bar b)$ by invariance under squaring. If $a$ is a unit, put $\pi=\sqrt{1+2a}-1$.
Its polynomial $T^2+2T-2a$ is Eisenstein. Every integral unit of the
quadratic extension has the form $c(1+t\pi)$ with $c$ a base unit
and $t$ integral, since $1,\pi$ form an integral basis. Its norm is
$c^2(1-2t-2at^2)$. Equality to $1+2b$ forces $c\equiv1\pmod2$.
Consequently $\bar t+\bar a\bar t^2=\bar b$, and conversely any
residue solution lifts to $t+at^2=-b$ by Hensel's lemma, giving
the required norm with $c=1$. Multiplying the residue equation by
$\bar a$ shows it is soluble exactly when
$\operatorname{Tr}(\bar a\bar b)=0$, by the image of $z^2+z$
in a finite field. If $a$ is even, the polynomial
$T^2+T-a/2$ is separable modulo two, so the quadratic algebra is
split or unramified and all units are norms. This also gives the
trace criterion. The local norm characterization of the Hilbert
symbol and the product formula now give the equality.
\end{proof}

\begin{theorem}[Two congruences for rational points]\label{dyadic}
For all primes $r\ge5$, the following implications hold over $\mathbb Q$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $r y^2=\Phi_r(x)$ implies $x\in1+4\mathbb Z_2$. If
$r\equiv3\pmod4$, then $x\in1+8\mathbb Z_2$.
\item $y^2=\Phi_r(x)$ and $v_2(x)=0$ imply $x\in-1+4\mathbb Z_2$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{dyadic}]
Write $x=A/B$ in lowest terms. Inversion preserves either equation
with $y$ replaced by $y/x^d$ when $x\ne0$. Write
$\theta=1/(s_1-2)$ as before. The element
\[
       \xi=AB-\theta(A-B)^2
         =\frac{(A-B\zeta)(A-B\zeta^{-1})}{2-s_1}
\]
is totally positive. Its norm is $\Phi_r(A,B)/r$, where
$\Phi_r(A,B)=B^{r-1}\Phi_r(A/B)$. In case (i) set $u=\xi$
and in case (ii) set $u=(2-s_1)\xi$. Thus $N_{K/\mathbb Q}u$ is
a rational square in both cases. Away from $r$ the factors $2-s_i$
are units. At each prime of $K$ away from $r$ at most one conjugate
of $\xi$ is divisible by that prime. Indeed, their differences are
$(\theta_j-\theta_i)(A-B)^2$ with $\theta_j-\theta_i$ a unit
for $j\ne i$, and if $A\equiv B$ locally then $AB$ is a unit.
The product of all conjugates having even valuation therefore forces
each valuation even. At $r$ use total ramification and residue degree
one. By Lemma~\ref{hilb}, $\lambda(u)$ pairs to zero with
$\lambda(v)$ for \emph{every} global unit $v$.

There is always a unit of negative norm. Choose an odd positive
quadratic nonresidue $j$ modulo $r$. The circular unit
$\zeta^{-(j-1)/2}(1-\zeta^j)/(1-\zeta)$ has norm congruent to
$j^d=-1\bmod r$ by total ramification, so its norm is $-1$.
Taking the other argument of Lemma~\ref{hilb} to be $-1$ gives
$\mathrm{tr}(\lambda(v))=1$ for such a unit. In particular
$\lambda(u)=1$ is impossible.

First let $A,B$ be odd. Then $\xi\equiv AB\pmod4$, so
$\lambda(\xi)$ is $0$ or $1$ according as $x\equiv1$ or
$-1\pmod4$. Also $\lambda(2-s_1)=1$ since
$\sigma\theta=\theta^2/(1+4\theta)$ gives $D(\theta)=0$
and $\lambda(-1)=1$. This proves both congruences modulo four in
the unit case. In case (i) the expansion
$\Phi_r(x)/r\equiv1+d(x-1)\pmod8$ now forces $x\equiv1\pmod8$
when $d$ is odd, since an odd square is one modulo eight.

It remains to exclude mixed parity in case (i). We can discard
$x=0$ and arrange $A$ even by inversion. Then $y$ is a dyadic unit,
and $1+x\equiv\Phi_r(x)\equiv r\pmod4$.
Up to a square $\xi$ is $U-\theta$ with $U=x/(x-1)^2\equiv x\pmod4$.
The rules~\eqref{rules} give
\[
 \lambda(\xi)=1+D(U)S^2=
 \begin{cases}1&r\equiv1\pmod4,\\1+S^2&r\equiv3\pmod4.\end{cases}
\]
The first case has been excluded. For the second choose $j$ with
$3j\equiv1\pmod r$ and take $v=s_1s_j$. Since $D(s_i)=1$,
invariance of trace under squaring and under cyclotomic automorphisms gives
\begin{align*}
 \mathrm{tr}\big((1+S^2)\lambda(v)\big)
  &=\mathrm{tr}\left((1+S)(S^{-1}+\bar s_j^{-1})\right)\\
  &=\mathrm{tr}\left(1+\bar s_3/S\right)
    =\mathrm{tr}(S^2)=1 .
\end{align*}
Indeed the two inverse terms have equal trace, the automorphism
$\zeta\mapsto\zeta^3$ takes $s_1/s_j$ to $s_3/s_1$, and
$\bar s_3=S^3+S$. The sum of the conjugates of $s_1$ is $-1$.
This contradicts Lemma~\ref{hilb}. All congruences obtained for
units are invariant under inversion.
\end{proof}

In particular, for coprime $A,B$ with opposite parity,
$\Phi_r(A,B)/r$ is never a square for any prime $r\ge5$.
In the notation of~\cite{SY}, for any odd $q>1$ at most one sign
can give a normalized square, and for even $q$ neither can.
When $r\equiv3\pmod4$, the sign must give $\pm q\equiv1\pmod8$.
This necessary condition does not require $q$ to be a prime power.

\begin{corollary}\label{oddbranch}
Let $n$ be odd. Assume the largest prime $r$ with $v_r(n)$ odd exists
and satisfies $r\ge5$.
If $1+x+\cdots+x^{n-1}=ny^2$ over $\mathbb Q$, then
$x\equiv1\pmod4$, and $x\equiv1\pmod8$ for $r\equiv3\pmod4$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{oddbranch}]
We apply the factorization argument of~\cite{PaperX} to an index
for which we need only a necessary local condition. Suppose $x\ne1$
and write $x=A/B$ in lowest terms. Put $m=n/r$, $P=A^m$, $Q=B^m$.
The integer $(A^n-B^n)/(A-B)$ is $n$ times a rational square,
so $r\mid P^r-Q^r$ and $P\equiv Q\bmod r$.
Thus $v_r(\Phi_r(P,Q))=1$ by binomial expansion.
Each other prime divisor $\ell$ of this factor has order $r$ for
$P/Q$ modulo $\ell$, so $\ell>r$ and $\ell\nmid P-Q$.
Its multiplicity in the whole sum is unchanged and is even by
the choice of $r$. Consequently $\Phi_r(P,Q)/r$ is a square,
so $x^m$ satisfies the congruence in Theorem~\ref{dyadic}(i).
Since $m$ is odd, raising a unit to $m$ preserves it modulo eight.
\end{proof}

\subsection{A coordinate from logarithms}
The logarithm will be computed on traces of local points. We
first justify integration on a single residue disc and then use
the hyperelliptic involution to place a point and its conjugate
in the same disc at two.

Use the invariant differentials on $J$ pulling back to the basis
$\omega_j=U^j\,dU/(2V)$, $0\le j<g$. Denote the corresponding abelian
logarithm by $\mathcal L$. It is an additive map on $J(\mathbb Q_2)$
with values in $\mathbb Q_2^g$. We also use its scalar extension to finite
unramified fields. We record the local justification of the integrals,
since the given equation need not have good reduction at two.

\begin{lemma}\label{disc}
For points reducing to the same smooth point of an integral chart at
two, the difference of abelian logarithms is obtained by integrating
the expansions of the $\omega_j$ in a smooth parameter, with both
parameter values in the same residue disc. This holds over finite
unramified extensions as well.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{disc}]
Restrict the Abel map to the generic fibre of the smooth locus of the
chart. It extends to the N\'eron model by the mapping property
\cite[Ch.~1]{BLR}. This argument also applies after unramified base
change. Translating by the image of the first section gives a map from
its completed disc to the formal group at the identity. Its coordinates
are integral power series with zero constant term in a parameter
centered at that section. On this formal group integrate invariant
differentials at the origin. After multiplying by a fixed scalar if
needed, the differential coefficients are integral. Termwise
integration in total degree $n$ introduces at most a denominator $n$,
as one sees by integration along the line from the origin. Thus these
logarithms converge on the maximal ideal. They are additive by
invariance and agree with the group logarithm, first near zero and
then on the whole formal subgroup by multiplication by a sufficiently
large power of two. Pullback gives precisely the indicated integrals
on the disc. At argument of valuation at least one the bound
$n-v_2(n)\to\infty$ justifies evaluation of the primitives.
\end{proof}

\begin{lemma}\label{logcols}
Let $H(T)$ be monic irreducible over $\mathbb F_2$ of degree $e$ and
let $a=T\bmod H$. Assume $F(a)F'(a)\ne0$. Put $b=\sqrt{F(a)}$ in
$\mathbb F_{2^e}$. Choose any integral lift $v$ of $b$ in the unramified
extension of degree $e$ and let $u$ be the Hensel lift of $a$ satisfying
$f(u)=v^2$. Define the class
\[
            E_H=\operatorname{Tr}\iota(u,v)\in J(\mathbb Q_2),
\]
where the trace denotes the sum of conjugates. Its logarithm is integral
and its reduction has entries
\begin{equation}\label{logformula}
 Y_{H,j}=\operatorname{Tr}_{\mathbb F_{2^e}/\mathbb F_2}
                   \frac{b a^j}{F'(a)}\qquad(0\le j<g).
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{logcols}]
The points $(u,v)$ and $(u,-v)$ are in the same smooth residue disc
with parameter $V$. Their images under $\iota$ are opposite since the
function $U-u$ has these two zeros and a double pole at infinity.
Write $U=U(V)$ there. The implicit function theorem gives an integral
power series in $V^2-v^2$ with constant term $u$. Thus
\[
      \omega_j=\frac{U(V)^j}{f'(U(V))}\,dV
      =\left(\sum_{n\ge0}c_n(V+v)^n\right)dV ,
\]
where $c_0=u^j/f'(u)$, all $c_n$ are integral, and $c_1$ is even because
$V^2-v^2=(V+v)^2-2v(V+v)$. By Lemma~\ref{disc},
\[
 \mathcal L_j(\iota(u,v))=\frac12\int_{-v}^{v}\omega_j
       =v c_0+\sum_{n\ge1} c_n \frac{2^n v^{n+1}}{n+1}.
\]
The linear term of the sum is even by the observation about $c_1$.
For $n\ge2$, $n-v_2(n+1)\ge1$. This proves the claimed residue after
taking the trace.
\end{proof}

\subsection{Kummer images of the same classes}
The logarithm columns just obtained determine which divisor
classes to use. To evaluate their descent images we need the
first correction to Frobenius for a lift of a root. The polynomial
below recovers this correction from $f$ modulo four.

Define the binary polynomial
\[
    \Delta_f(T)=\frac{f(T)^2-f(T^2)}2\bmod2.
\]
All coefficients of $f$ lie in $\mathbb Z_2$, so this is well-defined.
\begin{lemma}[First correction to Frobenius]\label{r6:frob}
For the lifts in Lemma~\ref{logcols},
\[
 D(f(u))=\Delta_f(a)+F'(a)^2 D(u).
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:frob}]
Subtract $f(\sigma u)$ via $f(u^2)$ and expand the second
difference modulo four. Since $f(u)=v^2$ gives $D(f(u))=0$, it follows
that $D(u)=\Delta_f(a)/F'(a)^2$. Applying $\sigma$ to $\theta=1/(s-2)$ gives
$\sigma\theta=1/(s^2-4)=\theta^2/(1+4\theta)$, so $D(\theta)=0$. Applying
\eqref{rules} to $u-\theta$ now gives
\[
  \lambda(u-\theta)
    =\frac{\Delta_f(a)}{F'(a)^2(a+Z)^2}+\frac{Z}{a+Z}.
\]
This equality takes place in a common residue extension. For the
Kummer class of a trace, sum over the $e$ conjugates of $a$ while
holding $Z$ fixed. This convention also works when the two residue
fields have nontrivial intersection.
\end{proof}

For polynomials over $\mathbb F_2$, let $[T^j]$ denote coefficient
extraction in degree $j$ and let $[B]_H$ denote remainder modulo
$H$. Define $M_H$ of degree less than $e$ by its value at $a$,
\[
 M_H(a)=\sqrt{\Delta_f(a)}\,H'(a)/F'(a).
\]
\begin{proposition}[Trace columns]\label{r6:columns}
Lagrange interpolation yields the two formulas
\begin{align}
 X_H:=\kappa(E_H)
 &= \left(\frac{M_H(Z)}{H(Z)}\right)^2+
               \frac{Z H'(Z)}{H(Z)}, \label{X}\\
 Y_{H,j}
 &= [T^{e-1}]\big[ T^j \sqrt{F(T)}\,H'(T)/F'(T)\big]_H .
 \label{Y}
\end{align}
The square root and division on the right of~\eqref{Y} take place
modulo $H$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r6:columns}]
By Lemma~\ref{r6:frob} the Kummer coordinate is a sum over the
conjugates of $a$. For~\eqref{X}, decompose $M_H(Z)/H(Z)$ into
fractions with simple poles at roots $a'$ of $H$ and numerators
$M_H(a')/H'(a')$. Square in characteristic two and add the logarithmic
derivative term. For~\eqref{Y}, the coefficient of $T^{e-1}$ in the
interpolant of a polynomial $B$ is $\sum_{a'} B(a')/H'(a')$.
These computations take place entirely in finite fields.
\end{proof}

\section{The divisibility criterion}
If a rational divisor class has even logarithm, its local class
will vanish modulo two. The key point is to deduce divisibility
by two over $\mathbb Q$ itself, so the operation can be repeated.
We then compare the first nonzero logarithmic digit with the
tangent direction of the curve at infinity.

Choose $g$ admissible polynomials $H_1,\dots,H_g$ as in
Lemma~\ref{logcols}. Set $Y_H=(Y_{H,j})_{0\le j<g}$ as a column
vector. Use columns $X_i=X_{H_i}$ and $Y_i=Y_{H_i}$,
regarding $\mathfrak k$ as $\mathbb F_2^d$ in the power basis of $Z$. Let $X,Y$
be the matrices of these columns. In the space $\mathfrak k\oplus\mathbb F_2^g$ set
\[
 \mathcal M=\langle(X_i,Y_i):1\le i\le g\rangle
              +(W\oplus0),\qquad e_*=(0,\ldots,0,1)\in\mathbb F_2^g.
\]
We require three checks in addition to~\eqref{sign}, \eqref{inert}
and~\eqref{wrank}.
\begin{align}
 &\operatorname{rank}(X)=\operatorname{rank}(Y)=g, \label{localrank}\\
 &(0,e_*)\notin\mathcal M,\label{tangent}\\
 &1+Z^{-2}\notin W. \label{affine}
\end{align}
\begin{proposition}\label{logrestriction}
Under~\eqref{sign}, \eqref{inert}, \eqref{wrank} and~\eqref{localrank},
the logarithm is integral on $J(\mathbb Q_2)$.
If $P\in J(\mathbb Q)$ and $\mathcal L(P)\ne0$, put
$n=\min_j v_2(\mathcal L_j(P))$. Then
\[
          \left(0,\overline{2^{-n}\mathcal L(P)}\right)\in\mathcal M.
\]
Moreover the Mordell--Weil rank of $J(\mathbb Q)$ is at most
$2g-\operatorname{rank}[\,W\ X\,]$, where $W$ in the matrix denotes
the columns $w_j$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{logrestriction}]
By~\eqref{dim} and the independence of the $X_i$, the classes $E_{H_i}$
are a basis modulo $2J(\mathbb Q_2)$. Hence every local point can be
written as a sum of these classes with binary coefficients plus twice
another point. Repeating the decomposition $m$ times gives a linear
combination with integral coefficients and a remainder in
$2^mJ(\mathbb Q_2)$. The logarithm is continuous on a compact group, so
the remainders have logarithms tending uniformly to zero.
Lemma~\ref{logcols} proves integrality. The reductions of the logarithm
and $\kappa$ on each local class therefore use the same coefficient
vector $c\in\mathbb F_2^g$, giving $Yc$ and $Xc$, respectively.

If a rational point has even logarithm then $Yc=0$, so $c=0$ and
$\kappa=0$. By the argument after~\eqref{wrank} it is twice a rational
point. Iterating $n$ times gives $P=2^nQ$ for $Q\in J(\mathbb Q)$.
At each step before the last, dividing by two subtracts one from
the least valuation of the logarithm coordinates, since $\mathcal L$
is additive. The process therefore stops at $Q$ with
$\mathcal L(Q)=2^{-n}\mathcal L(P)$ and nonzero reduction. For this
$Q$ the local pair is $(Xc,Yc)$ with $Xc\in W$. Subtracting
$(Xc,0)$ gives the asserted inclusion. Finally $\kappa$ injects
$J(\mathbb Q)/2J(\mathbb Q)$ into $W\cap\operatorname{im}X$, whose
dimension is the stated bound. Mordell--Weil and the absence of
rational $2$-torsion identify the source dimension with the rank.
\end{proof}

\begin{theorem}[A finite test for a prime index]\label{test}
If all six conditions~\eqref{sign}, \eqref{inert}, \eqref{wrank},
\eqref{localrank}, \eqref{tangent} and~\eqref{affine} hold, then
$D_r(\mathbb Q)=\{(1,\pm1)\}$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{test}]
Suppose that $x\ne1$. We cannot have $x=0$ since $1/r$ is not a
rational square. Inverting $x$ and replacing $y$ by $y/x^d$ preserves
the equation by reciprocity, so take $v_2(x)\ge0$. Let $(U,V)$ be the
point of Lemma~\ref{quot}.

If $v_2(x)>0$, then $\Phi_r(x)\equiv1+x\bmod 4$. The value $y$ is a
$2$-adic unit and $r\equiv3\bmod4$, forcing $x\equiv2\bmod4$.
It follows that $U\equiv2\bmod4$ and $D(U)=1$. Since $D(\theta)=0$,
the class of this point has
$\kappa=\lambda(U-\theta)=1+Z^{-2}$, contrary to~\eqref{affine}.

If $v_2(x)=0$, put $m=v_2(x-1)\ge1$. Then $v_2(U)=-2m$, so the leading
term of $f$ gives $v_2(V)=-dm$. At infinity use
\[
        w=1/U,\qquad t=U^g/V,\qquad
        w=t^2 \mathcal B(w),\qquad \mathcal B(w)=w^d f(1/w).
\]
This gives a smooth integral chart at $(0,0)$ since $\mathcal B(0)=1$. The
point is in this disc with $v_2(t)=m$. The unique formal solution has
$w=t^2 \mathcal A(t^2)$, $\mathcal A\in 1+T\mathbb Z_2[[T]]$. In this coordinate,
\[
 \omega_j=-\frac t2 w^{g-j-2}\,dw
 = -t^{2(g-j-1)}
 \mathcal A(t^2)^{g-j-2}\big(\mathcal A(t^2)+t^2 \mathcal A'(t^2)\big)\,dt .
\]
Only even powers of $t$ occur and all coefficients are integral.
Thus the primitives have odd denominators. The last logarithm
coordinate is $-t$ plus terms in $t^3\mathbb Z_2$, and all earlier
coordinates belong to $t^3\mathbb Z_2$ by Lemma~\ref{disc}.
The normalized reduction of the logarithm is exactly $e_*$. This
contradicts Proposition~\ref{logrestriction} and~\eqref{tangent}.
Finally, $\Phi_r(1)=r$ gives the two claimed points.
\end{proof}

\subsection{A reduced test using one trace}
We now recover the conclusion without computing a basis for $W$,
the intersection of two subspaces or the affine test. We return to the inert situation
$r=4g+3$ and the notation of Section~3.

\begin{theorem}[One pairing]\label{onepair}
Assume~\eqref{inert} and~\eqref{sign}. Choose $g$ pairs as
in~\eqref{X}--\eqref{Y} with both $X$ and $Y$ of rank $g$. Put $c_*=Y^{-1}e_*$.
If a unit $v$ with $\operatorname{sgn}(v)\in S$ satisfies
\[
       \mathrm{tr}\big(\lambda(v) X c_*\big)=1 ,
\]
then $D_r(\mathbb Q)=\{(1,\pm1)\}$. The pairing itself uses only the columns in the support of $c_*$,
after the local ranks have been verified.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{onepair}]
By Lemma~\ref{hilb}, a global Kummer class mapping to zero under
$\kappa$ has signature orthogonal to all unit signatures. These
span the entire space by~\eqref{sign}. The class is therefore
trivial by the class number and signature argument of Section~2.
In particular~\eqref{wrank} follows automatically by applying
this argument to products of the $\varepsilon_j$.
Moreover $S$ is totally isotropic for the dot product, since
intersections of its defining final blocks have even cardinality.
Consequently $\lambda(v)$ pairs trivially with every global
Kummer image by Lemmas~\ref{arith} and~\ref{hilb}.
More precisely, apply Lemma~\ref{hilb} to $v$ and each
$\varepsilon_j$ defining the columns of $W$. Both signatures
belong to $S$, so $\lambda(v)$ is orthogonal to every column
and hence to all of $W$, even if the rational image is smaller.
Thus $Xc_*\notin W$, equivalently
$(0,e_*)\notin\mathcal M$. Theorem~\ref{dyadic} leaves only the
infinity disc for $x\ne1$. The argument at infinity in
Theorem~\ref{test} and Proposition~\ref{logrestriction} yield
a contradiction there.
\end{proof}

\section{Certificates and consequences}
We give all columns for the smallest index in the application
to the two equations of Shi and Yang. The calculation uses binary
linear algebra after the reduction of $f$ modulo four. We then
specify the order of the tests and the dimensions obtained in
the larger range.

\subsection{The index 19 calculation}
\begin{proposition}[The genus-four certificate]\label{r6:nineteen}
At $r=19$ the two exclusions in the divisibility test hold.
The Mordell--Weil rank of the quotient Jacobian is at most two.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r6:nineteen}]
For $r=19$ the quotient has genus four. In increasing powers of $U$,
the coefficients of $19f$ are
\[
               (1,19,152,665,1729,2717,2508,1254,285,19).
\]
Encode a binary polynomial $\sum a_iT^i$ by $\sum a_i2^i$, and use
the same convention for vectors with coordinate zero first.
Then $F=827$ and $\Delta_f=199563$. For irreducibility, the orbit of $Z$ under
Frobenius has length the least $e>0$ with $2^e\equiv\pm1\pmod{19}$,
by the inverse-pair description in Lemma~\ref{quot}.
Since $2^9\equiv-1$ and $2^3\not\equiv\pm1$, its length is nine. For the sign vectors use the low bit for the last embedding,
so the final $2j$ signs correspond to the mask $2^{2j}-1$.
In order of increasing $k$ the eight signatures of the $e_k^+$
are encoded by $504,60,113,102,201,365,330,170$. Their rank is eight.
The four global columns are $(152,320,484,446)$ in the encoding above.
Equations~\eqref{X}--\eqref{Y} give the following local columns.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
$H$ & Encoding of $H$ & $X_H$ & $Y_H$\\
\midrule
$T$ &2&338&1\\
$T^2+T+1$ &7&380&11\\
$T^3+T+1$ &11&359&3\\
$T^4+T+1$ &19&264&15\\
\bottomrule
\end{tabular}
\end{center}
For a direct verification of these four rows, put
$B_H=[H'/F']_H$ and $C_H=[B_H\sqrt F]_H$. The following intermediate
remainders use the same encoding. Only the last column is taken
modulo $F$, the others modulo $H$.
\[
\begin{array}{c|ccc|ccc|c}
 H& F&F'&\Delta_f&B_H&M_H&C_H&H^{-1}\\\hline
 2 &1&1&1&1&1&1&413\\
 7 &1&3&0&2&0&2&190\\
 11&7&1&6&5&2&7&467\\
 19&1&3&7&14&2&14&54
\end{array}
\]
For example, $H=7$ gives $M_H=0$ and $H'=1$, so
$X_H$ is $T$ times the inverse encoded by $190$, giving $380$.
The top coefficients of $T,T^2,T^3,T^4$ modulo $T^2+T+1$ are
$1,1,0,1$, giving $Y_H=11$. In general the two middle products
can be checked by squaring $M_H,C_H$ modulo $H$ and comparing with
$B_H^2\Delta_f,B_H^2F$, respectively. The four polynomials
$H$ are irreducible by trial division through degree two.

Here is a short independent check of the point exclusion by
Theorem~\ref{onepair}. Reducing the eight signature columns in
order, always using the highest set bit as pivot, leaves
$504,60,113,23,201,6,10,3$. Their highest bits are distinct.
For $X$ the corresponding remainders are $338,46,27,90$ after
the third column is reduced against the second. Their final
pivot positions are distinct. For $Y$ the reduced columns are
$1,11,3,4$. The sum of columns two and three gives $Yc_*=8$
and $Xc_*=27$. The unit $v=e_1^+e_2^+e_6^+e_8^+$ has sign mask
$504\mathbin{\oplus}60\mathbin{\oplus}365\mathbin{\oplus}170=3$,
where $\oplus$ denotes binary addition. Using~\eqref{rules},
its four $\lambda$ masks are $278,380,241,3$, with sum $152$.
The product of the polynomials encoded by $27$ and $152$ is
encoded by $3304$, with remainder $4$ modulo $827$.
Thus $\lambda(v)Xc_*=Z^2$, of trace $\mathrm{tr}(Z)=1$ by
the coefficient of degree eight of $F$. This proves the index
$19$ assertion without searching a list of masks or using any
of the other $51$ calculations.

For comparison, each of $W,X,Y$ has rank four. To check the remaining conditions
by hand, use the same binary convention for coefficient vectors.
Let $W_0$ have the four displayed global columns. Of the sixteen
possible values of $c$, the complete set with $Xc=W_0b$ is
\[
\begin{array}{c|r|r|r}
c&Xc&b&Yc\\ \hline
0&0&0&0\\
2&380&5&11\\
9&90&12&14\\
11&294&9&5
\end{array}
\]
For instance $c=9$ adds the first and fourth columns of $X$.
Their binary sum is $90$, equal to the sum of the third and
fourth columns of $W_0$. The corresponding sum for $Y$ is $14$.
Thus the possible values of $Yc$ form a plane missing the tangent
vector $8$. For the affine test take the binary dot product with the vector
encoded by $24$. It is zero on all four global columns and one
on $1+Z^{-2}=338$, so the latter vector is outside $W$.

This proves both required
exclusions. The plane has dimension two, so
Proposition~\ref{logrestriction} gives a rank bound of two for
the genus-four Jacobian.
\end{proof}

\subsection{The remaining indices}
The same calculation can be made without a choice of generators
for $J(\mathbb Q)$. We give a deterministic order for selecting
the local polynomials and a separate count for each preliminary
obstruction. Failure of a test is inconclusive.

\begin{proof}[Proof of Theorem~\ref{main} and Corollary~\ref{binary}]
We describe the finite rank calculation. For the reduction of
$\Delta_f$ modulo two, if $f=\sum_i c_iT^i$, the expansion gives
\[
 \Delta_f\equiv\sum_i\binom{c_i}{2}T^{2i}
   +\sum_{i<j} c_ic_j T^{i+j}\pmod 2.
\]
Only $c_i\bmod4$ is needed. In a binary field of degree $e$ the
square root of $a$ is $a^{2^{e-1}}$.
Run through the primes $7\le r<1024$ with $r\equiv3\bmod4$.
Construct~\eqref{poly} modulo four and apply~\eqref{inert} and
\eqref{sign}. For each surviving index solve for the $g$ signature
vectors and test~\eqref{wrank}. In increasing degree from one through
fifteen enumerate binary monic polynomials by increasing encoding.
Skip reducible polynomials and those dividing $FF'$. Evaluate
\eqref{X} and~\eqref{Y}, retaining each pair whose first column
increases the rank, until $g$ pairs are obtained. Test the three
remaining conditions by binary row reduction. A search stopping
short of $g$ columns would give no certificate.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Required & Observed for each listed prime\\
\midrule
$\dim W$ & $g$ & $g$\\
$\operatorname{rank}X,\ \operatorname{rank}Y$ & $g,g$ & $g,g$\\
$\dim(\mathcal M+\langle(0,e_*)\rangle)$ & $2g+1$ & $2g+1$\\
$\dim(W+\langle1+Z^{-2}\rangle)$ & $g+1$ & $g+1$\\
\bottomrule
\end{tabular}
\end{center}
For a monic polynomial $P$ of degree $s$ over $\mathbb F_2$,
irreducibility is tested by $T^{2^s}\equiv T\bmod P$ and
$\gcd(P,T^{2^{s/l}}-T)=1$ for every prime $l\mid s$. Indeed the
first polynomial difference has simple roots and contains exactly
the irreducible factors whose degrees divide $s$. Every proper
divisor of $s$ divides $s/l$ for some such $l$, which proves the
criterion. The implementation also runs the redundant gcd checks
with exponent $2^k$ for every $1\le k\le s/2$. For row reduction we add columns over $\mathbb F_2$,
using the largest nonzero coordinate as a pivot until a new pivot
or the zero vector is reached.

Of $87$ candidate primes, $23$ fail~\eqref{inert} and another $12$
fail~\eqref{sign}. The following table gives the upper bound
$B_r=2g-\operatorname{rank}[\,W\ X\,]$ for each remaining prime.
These binary dimensions bound the Mordell--Weil ranks from above.
The argument does not require equality.
\begin{center}
\small
\begin{tabular}{@{}r l@{}}
\toprule
$B_r$& $r$\\\midrule
0&7\\
1&11, 383\\
2&19, 23, 67, 71, 103, 199, 487\\
3&47, 79, 191, 271, 367, 443, 523, 907, 991\\
4&83, 131, 167, 211, 227, 263, 563, 647, 743, 787, 823, 887, 947, 983\\
5&59, 107, 139, 347, 379, 479, 619, 719, 859, 863\\
6&179, 359, 503, 599\\
7&587\\
8&419, 467\\
9&1019\\
10&839\\
\bottomrule
\end{tabular}
\end{center}

The indices passing both preliminary tests are precisely the $52$
listed in $\mathcal R$. All of them pass the remaining checks.
Theorem~\ref{test} proves the claim. Since $\Phi_{38}(q)=\Phi_{19}(-q)$,
the two equations~\eqref{fixed} are the specializations $x=q,-q$.
For the homogeneous assertion divide by $B^{r-1}$, a rational square.
One obtains $x=A/B\ne1$ on $D_r$, an impossibility.
\end{proof}

\subsection{Dual certificates for the two exclusions}
The last two nonmembership conditions can also be certified by
linear functionals. All matrices in the following verification are
binary. Represent $W$ by the $d$ by $g$ matrix $W_0$ of its chosen
columns and write $z$ for the vector of $1+Z^{-2}$. The two
conditions are equivalent to existence of row vectors $u,v,w$
of lengths $d,g,d$ satisfying
\[
 uW_0=0,\qquad uX+vY=0,\qquad ve_*=1,\qquad
 wW_0=0,\qquad wz=1.
\]
Indeed the first three identities say that $(u,v)$ kills the
columns defining $\mathcal M$ and takes value one on the tangent
vector. The other two do the same for the affine class. Conversely
a vector outside a subspace extends a basis of it to an independent
set. Assign value zero on the subspace and one on the extra vector,
then extend the functional to a basis of the ambient space.

At $r=19$ the allowable logarithm masks are $0,11,14,5$.
The mask $10$ has even dot product with all four and odd dot
product with $8$. Indeed $11$ meets $10$ in two bits, as
does $14$. Thus $v$ can be chosen as $10$. To see directly that
it extends to a row $u$, define $u(W_0 b+Xc)=vYc$. If two
representations differ, their difference has $Xc'\in W$ and
$vYc'=0$ by the mask calculation, proving well-definedness.
The affine row is $w=24$ as above. These checks separate the
two residue classes without requiring equality in the rank bound.

\subsection{Points of degree two and three}\label{sec:lowdeg}
A trace of an algebraic point on $D_r$ carries extra information.
All real conjugates map to a single sign interval on $C$.
Consequently the trace class is divisible by two globally.
We will use this before normalizing its logarithm. This is a
symmetric-power argument in the spirit of Siksek~\cite{Siksek}.
We give the local calculations at two, including ramified points,
since we do not assume a smooth proper model at that prime.

Set $\mathcal R_3$ equal to the following subset of $\mathcal R$:
\[
\begin{gathered}
19,67,79,103,139,199,211,271,367,379,487,\\
523,619,787,823,859,907,991 .
\end{gathered}
\]
For a point $P=(x,y)$ its degree means $[\mathbb Q(x,y):\mathbb Q]$.
At a dyadic place reduce $x$ in the projective line, allowing
the value $\infty$.

\begin{theorem}\label{th:cubic}
Let $r\in\mathcal R$, $r\ge19$, and $P\in D_r(\overline{\mathbb Q})$
have degree at most three. If $r\notin\mathcal R_3$, assume in
addition that no dyadic reduction of $x$ has multiplicative order
three. Then either $P=(1,\pm1)$ or $P$ has degree two. In the
quadratic case its nontrivial conjugate is one of
\[
             (x,-y),\qquad
             (1/x,y/x^d)
\]
with the latter alternative requiring $x\ne0$.
In particular for every cubic number field $E$ and $r\in\mathcal R_3$,
\[
                     D_r(E)=\{(1,\pm1)\}.
\]
This conclusion also holds for all the indicated $50$ primes if
$E$ has no prime of residue degree two above two.
\end{theorem}

We first record the finite information used in the proof.
Write $\mathcal V=\{v:(0,v)\in\mathcal M\}$ and use the standard
basis $e_0,\ldots,e_{g-1}$ in the ordering of the logarithm.
For each of the $50$ primes the tests are
\begin{align}
  \mathcal V\cap\langle e_{g-2},e_{g-1}\rangle
       &=\mathcal V\cap\langle e_0,e_{g-1}\rangle=0, \label{eq:planes}\\
  (F'\bmod H,\Delta_f\bmod H)&\ne(0,0)
        \quad(H=T^3+T+1,\ T^3+T^2+1). \label{eq:cubicdisc}
\end{align}
For $r\in\mathcal R_3$ one also has
\begin{equation}\label{eq:quadthrow}
                   F'(1)=0,\qquad \Delta_f(1)=1 .
\end{equation}
To verify~\eqref{eq:planes}, separately append the two columns
$(0,e_j),(0,e_{g-1})$ to the matrix of $\mathcal M$ for $j=g-2,0$.
In each case its rank increases from $2g$ to $2g+2$. For the
other tests reduce $F'$ and $\Delta_f$ by binary polynomial division.
The complete outputs are in \path{cubic.csv}. At $19$ no further
enumeration is needed. The plane of masks $0,11,14,5$ meets each
of $\{0,4,8,12\}$ and $\{0,1,8,9\}$ only at zero. With $F=827$ and
$\Delta_f=199563$, divide by the polynomials of encodings $11,13,3$
in turn. The pairs of remainders are $(1,6),(0,7),(0,1)$.
This gives all three checks directly.

\begin{lemma}\label{l:oddmom}
Let $t_1,\ldots,t_b$ be a Galois-stable multiset over $\mathbb Q_2$
in the open unit disc, with $b\le2g$. The sum of logarithms in the
infinity chart of Theorem~\ref{test} is either zero, in which case
the multiset is invariant under $t\mapsto-t$, or has normalized
reduction supported on the final $\lceil b/2\rceil$ coordinates.
Zeros in the multiset are permitted.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{l:oddmom}]
The logarithm series obtained there converge at every such $t_i$.
Indeed the map on the completed smooth chart used in
Lemma~\ref{disc} can be evaluated over the integers of any finite
extension, using the same formal group after scalar extension.
The integrated series converge for every positive valuation since
$n v_2(t)-v_2(n)\to\infty$. Thus no mapping property after ramified
base change is needed. In reverse order the series have the form
\[
  \mathcal L_{g-1-j}(t)
   =-\frac{t^{2j+1}}{2j+1}
        +\sum_{m>j} a_{jm}t^{2m+1},
       \qquad a_{jm}\in\mathbb Z_2,\quad 0\le j<g.
\]
Let $P(T)=\prod_i(1-t_iT)=1+\sum_{l=1}^b c_lT^l$.
Each $c_l$ is rational over $\mathbb Q_2$ and lies in $2\mathbb Z_2$
by the strict inequality on the $t_i$. If every odd coefficient
vanishes, the multiset is invariant under negation and all sums
vanish. Otherwise put $a=\min_{l\ {\rm odd}}v_2(c_l)$ and extend
the coefficients by zero above $b$. With $s_l=\sum_i t_i^l$ one has
\[
  s_l\equiv-c_l\pmod{2^{a+1}}\qquad(l\text{ odd}).
\]
Indeed compare coefficients in $P\sum_{l\ge1}s_lT^l=-TP'$.
The terms with an odd $c_i$ index carry the factor $2^a$
and another two from the positive power sum. Those with even
index carry two from $c_i$ and $2^a$ from the earlier odd power
sum by induction. Finally $lc_l\equiv c_l\bmod 2^{a+1}$ for odd $l$.
Let $l_0$ be the largest odd index attaining the minimum.
Then the coordinate with $2j+1=l_0$ in the displayed series sum
has valuation $a$, every earlier coordinate in the original ordering
has larger valuation, and all coordinates have valuation at least
$a$. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cubic}]
The degree-one case follows from Theorem~\ref{main}. Suppose $P$
has degree $b=2$ or $3$. We have $x\ne1$ and $y\ne0$, since a
primitive $r$th root has degree $r-1$. Let $Q$ be its image on $C$
and let $R\in J(\mathbb Q)$ be the sum of $\iota(Q_i)$ over the
$b$ embeddings of $\mathbb Q(P)$, counting repetitions. The
Kummer representative is totally positive. Indeed at a real
embedding,
\[
  U_i+\tfrac14=\frac{(x_i+1)^2}{4(x_i-1)^2}\ge0,
       \qquad \theta_j<-\tfrac14 ,
\]
and a complex conjugate pair contributes a positive real factor
at every embedding of $K$. By Lemma~\ref{arith} and~\eqref{sign}
this class is trivial. In particular $R\in2J(\mathbb Q)$
and $\mathcal L(R)\in2\mathbb Z_2^g$ by
Proposition~\ref{logrestriction}.

Consider the $b$ embeddings now in $\overline{\mathbb Q}_2$.
Reduction $x_i=1$ in the residue field puts $Q_i$ in the
infinity disc. Otherwise $U_i$ is integral. Its residue $a$ is
zero if $x_i$ reduces to zero or infinity, and is one if the
reduction of $x_i$ has order three. The only further possibility
comes from residue degree three. In that case a nontrivial
reduction of order seven gives an $a$ of degree three, since
$a=0,1$ were accounted for. In both nonzero finite cases the
local field generated by the coordinates is unramified, as its
residue degree is at least two and its degree is at most three.
At a singular residue with $F'(a)=0$, applying $D$ to $f(U_i)=V_i^2$
gives $0=\Delta_f(a)+F'(a)^2 D(U_i)=\Delta_f(a)$.
This is impossible by~\eqref{eq:cubicdisc} or~\eqref{eq:quadthrow}
and the residue assumption. Thus $a=1$ has been excluded and
every remaining finite residue is smooth, since $F'(0)=1$.
Also $F(a)\ne0$ by irreducibility and $d>3$.

At a smooth finite residue $a$ the logarithm reduces modulo the
maximal ideal to
\[
       \frac{\sqrt{F(a)}}{F'(a)}(1,a,\ldots,a^{g-1}).
\]
For an unramified reference lift this was proved before taking
the trace in Lemma~\ref{logcols}. For other points of the same
disc it suffices to check that their difference contributes zero
modulo the maximal ideal, even in a ramified extension.
As in Lemma~\ref{l:oddmom}, the formal map based at the unramified
reference section may be evaluated after base extension. In a
parameter $V$ centered at the reference value $v$, the coefficient
of $dV$ in $\omega_j$ is an integral series in $V^2-v^2$.
Each power $(V^2-v^2)^k$ has an integral polynomial primitive
since the denominators are odd. After subtraction of the value
at $v$ this primitive is divisible by $(V-v)^{k+1}$ over the
integer ring. The infinite sum therefore converges throughout
the open residue disc and has zero reduction. At infinity all
logarithms reduce to zero. As $\mathcal L(R)$ is even, the sum
of the displayed vectors vanishes. Distinct $a$ give independent
vectors by Vandermonde, since their number is at most $3\le g$.
Every finite residue must therefore occur an even number of times.
A cubic residue would occur with its two distinct conjugates
once each. Thus the finite part is empty or a pair over $a=0$.

The subsets over $a=0$ and over the infinity disc are separately
stable under the local Galois group, so each sum of logarithms
has coordinates in $\mathbb Q_2$. If all points lie in the
infinity disc, apply Lemma~\ref{l:oddmom}.
A nonzero normalized logarithm would lie in the first forbidden
plane of~\eqref{eq:planes} by Proposition~\ref{logrestriction}.
Hence the parameters pair under negation. None is zero because
$x_i\ne1$. There must be two, giving points on $C$ interchanged
by $(U,V)\mapsto(U,-V)$.

Otherwise take the two points over zero. Their $V$ values reduce
to one and $s=V_1+V_2$ belongs to $2\mathbb Z_2$ since the pair
is Galois-stable locally. The sum of their logarithms is the
integral from $-V_2$ to $V_1$ on this disc. If $s\ne0$, its
normalized reduction is $e_0$. Indeed, using $-V_2$ as centre
in the same expansion, all terms with $k\ge1$ give multiples
of $s^2$ in the integer ring. The constant coefficient reduces
to $e_0$ by $a=0$. If $s=0$ the two points are exchanged by the
involution, by uniqueness in the implicit function theorem.
In degree three there is also a single infinity point with nonzero
logarithm of direction $e_{g-1}$. Its leading term cannot cancel
that of the finite pair, so the normalized direction of the sum is
nonzero in the second forbidden plane. This excludes degree three.
In degree two the same plane forces $s=0$.

In all surviving quadratic cases we have $U_1=U_2$ and $V_1=-V_2$.
The two preimages in the $x$ coordinate are identical or inverse,
by cross multiplication. For identical coordinates the $y$ values
are opposite, and for inverse coordinates the oddness of $d$ gives
$y_2=y_1/x_1^d$. A cubic field has no quadratic subfield, proving
the last assertions.
\end{proof}

\subsection{Two quotients and unrestricted cubic fields}\label{sec:companion}
We now drop~\eqref{inert} and~\eqref{sign}. Let
\[
 \mathcal P=\{r\text{ prime}:19\le r<1024,\ r\equiv3\bmod4\}
      \setminus\{163,491,547,607,827\}.
\]
It has $80$ elements. The split descent and the extra digit at $31$
come from the rational-point argument of~\cite{PaperX}. We include
their proofs. We will use them on two curves, compare the directions of
traces, and remove the restriction on the residue of $x$ in
Theorem~\ref{th:cubic}.

The second quotient, denoted by $C^\star$, has coordinates
\[
 T=-\frac{x}{r(x+1)^2},\quad B=\frac{r^{(1-d)/2}y}{(x+1)^d},
 \qquad B^2=f^\star(T)
 =r^{1-d}(1+4rT)^d f\left(\frac{-rT}{1+4rT}\right).
\]
Indeed $T=-U/(r(1+4U))$ and $1+4rT=(x-1)^2/(x+1)^2$.
The roots are
\[
 \theta_i^\star=-\frac{\theta_i}{r(1+4\theta_i)}
               =-\frac1{r(2+\zeta^i+\zeta^{-i})}<-\frac1{4r}.
\]
The polynomial is monic because the leading coefficient is
$r(-1)^d\prod_i(1+4\theta_i)=1$, by $\Phi_r(-1)=1$ and $\Phi_r(1)=r$.
The roots generate $K$, are integral and distinct away from $r$,
and occur in reverse order in the original embeddings.
Since $r\equiv-1\bmod4$ we have $\theta_i^\star\equiv\theta_i\bmod4$
at two, hence $f^\star\equiv f\bmod4$. Both quotients have the
same $F,\Delta_f$ and the same columns~\eqref{X}--\eqref{Y}.
Let $Q_0$ be the image on $C^\star$ of $(1,1)$ and let $-Q_0$
denote its hyperelliptic conjugate.

\begin{theorem}\label{th:two}
For every $r\in\mathcal P$ and every cubic number field $E$,
\[
                         D_r(E)=\{(1,\pm1)\}.
\]
Every quadratic point with rational $x$ has conjugate $(x,-y)$.
If $x$ is irrational the field is imaginary quadratic, and its
nontrivial automorphism acts in one of the following ways.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(x,y)\mapsto(1/x,-y/x^d)$. Here $F'(1)=1$ and the dyadic
residues of $x$ have order three.
\item $(x,y)\mapsto(1/x,y/x^d)$. Here $r=23$ or $31$ and the two
dyadic residues of $x$ are $0$ and $\infty$.
\end{enumerate}
These are necessary conditions. In addition, on the smooth completions,
\[
 \begin{aligned}
 C(\mathbb Q)&=\{\infty\} &&\text{if }F'(1)=0\quad(40\text{ indices}),\\
 C^\star(\mathbb Q)&=\{\infty,Q_0,-Q_0\} &&\text{if }r\ne23,31
                                       \quad(78\text{ indices}).
 \end{aligned}
\]
\end{theorem}

\subsubsection*{Global classes with defective signatures}
In either descent use
$\mathfrak k=\mathbb F_2[Z]/F=\prod_{\nu=1}^h\mathbb F_2[Z]/F_\nu$
with $F_\nu$ the distinct irreducible factors. The variable $Z$
represents both $\bar\theta$ and $\bar\theta^\star$.
The valuation argument of Lemma~\ref{arith} applies unchanged,
including at $r$, and its integral and negative valuation cases
also give even valuations for local Kummer classes componentwise
at two. Thus $\kappa$ is defined as before. Let $A,D_0$ have as
columns the signs and the $\lambda$ values, respectively, of $e_k^+$.
For $C$ use $S$ as before. For $C^\star$ use $S^\star$, generated
by \emph{initial} blocks of $2j$ negative signs by the reversed
ordering. Write
\[
 W=D_0(A^{-1}S),\quad W^\star=D_0(A^{-1}S^\star),\qquad
 W_{\rm pos}=D_0(\ker A)
\]
where $A^{-1}$ means inverse image. We test the following conditions
\begin{equation}\label{eq:joint}
 \operatorname{rank}\binom A{D_0}=d-1,\qquad
 \dim A^{-1}S=\dim W=\dim A^{-1}S^\star=\dim W^\star=g .
\end{equation}
\begin{lemma}[Joint sign and local conditions]\label{r6:sign}
Under~\eqref{eq:joint}, both quotient curves satisfy the global
criterion~\eqref{eq:splitglobal}, with their respective sign spaces.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:sign}]
The joint map kills squares. The $d-1$ positive-norm units are
therefore independent modulo squares of the full unit group.
Adjoin $-1$, of negative norm. By Dirichlet's theorem these $d$
classes give the whole unit group modulo squares. Hence the index
of the circular units is odd, since multiplication by two is
surjective on the finite quotient. For prime conductor that index
equals the class number of $K$ as recalled in~\cite[p.~1]{Dummit}.
The ideal argument after~\eqref{sign} therefore still gives a unit
representative. Its norm is positive, so the factor $-1$ is absent.
For $C$ we obtain
\begin{equation}\label{eq:splitglobal}
 \kappa(J(\mathbb Q))\subset W,\qquad
 P\in J(\mathbb Q),\quad \kappa(P)=0\ \Longrightarrow\ P\in2J(\mathbb Q),
\end{equation}
by injectivity of $D_0$ on $A^{-1}S$. The same holds with stars.
A totally positive representative gives a column in $W_{\rm pos}$
on either curve.
\end{proof}

\subsubsection*{A local basis in the product of fields}
The two-torsion description used in~\eqref{dim} now has $h$ orbits
of odd sizes, since the orbit sizes divide $d$. The even subsets
of orbits have dimension $h-1$. Thus the local dimension modulo
twice the group is $g+h-1$. Use columns $X_H,Y_H$ from
\eqref{X}--\eqref{Y} with $H$ coprime to $FF'$. All denominators
are units. The calculations apply in each component, including
$D(\theta^\star)=0$ by the congruence modulo four.

Choose $g$ such columns with $\operatorname{rank}X=g$.
In the notation of Lemma~\ref{logcols} write $k_H=\mathbb F_2[T]/H$.

\begin{lemma}\label{lem:extraclassesVIII}
For $c\in k_H$ choose an integral lift $\widehat c$, put $v'=v+2\widehat c$ and solve $f(u')=v'^2$ in
the same disc. Put $E_{H,c}=\operatorname{Tr}(\iota(u',v')-\iota(u,v))$.
Then $\kappa(E_{H,c})=0$, and
\[
 \mathcal L_j(E_{H,c})/2\bmod2=\operatorname{Tr}_{k_H/\mathbb F_2}
                      \frac{ca^j}{F'(a)}.
 \tag{S4}
\]
Their Kummer images admit representatives $1+4w$. The bits
$B_\nu=\operatorname{Tr}_{\mathbb F_2[T]/F_\nu\,/\,\mathbb F_2}(\bar w_\nu)$
are
\[
 B_\nu(H,c)=\operatorname{Tr}_{k_H/\mathbb F_2}
 \left(\frac{c^2+bc}{F'(a)}\frac{F_\nu'(a)}{F_\nu(a)}\right).
 \tag{S5}
\]
As $H,c$ vary these vectors span the even-weight subspace of
$\mathbb F_2^h$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:extraclassesVIII}]
Integration from $v$ to $v'$ uses the same estimates as Lemma~\ref{logcols}, giving
(S4). Taylor expansion gives $(u'-u)/4\bmod2=(c^2+bc)/F'(a)$.
Take the norm of $1+(u'-u)/(u-\theta)$ modulo eight. Summing over
the conjugates of $a$ and then over the roots of $F_\nu$ gives (S5)
since $\sum_{F_\nu(z)=0}1/(a+z)=F_\nu'(a)/F_\nu(a)$.
The bits are additive and invariant under a square change between
representatives congruent to $1\bmod4$. Indeed $(1+2s)^2=1+4(s+s^2)$,
and a square root of a unit reducing to $1$ also reduces to $1$.

For a vector orthogonal to all columns (S5), put
$P=\prod_{\nu\text{ in its support}} F_\nu$ and $A=P'/(P F')$.
For every admissible $a$ the trace pairing gives
$\sqrt{A(a)}=b A(a)$, because
$\operatorname{Tr}(c^2 A)=\operatorname{Tr}(c\sqrt A)$ for every $c$.
Thus $A(1+FA)=0$ as a rational function, by infinitely many
specializations. This gives $P'=0$ or $(F/P)'=0$. Separability implies
$P=1$ or $P=F$. Both choices give orthogonality, proving the assertion.
\end{proof}

\begin{lemma}[Directions of rational logarithms]\label{r6:span}
Assume~\eqref{eq:joint}. If $\dim\mathcal M=2g$, every nonzero
vector in the $\mathbb Q_2$-span of rational logarithms has
normalized direction in $\mathcal V$. The corresponding assertion
holds on the second quotient with starred data.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:span}]
Together with the selected classes, $h-1$ classes with independent
bits form a basis, by applying first $\kappa$ and then the bits to
a relation. All arguments also apply on $C^\star$.

The local logarithm is integral on the group. Repeatedly subtract
a sum of these basis representatives and divide by two. The remaining
logarithms multiplied by $2^m$ tend uniformly to zero by compactness.
Consequently $(\kappa,\mathcal L\bmod2)$ always has the form $(Xc,Yc)$.
Build $\mathcal M,\mathcal V$ as before and use $W^\star$ instead
of $W$ for $\mathcal M^\star,\mathcal V^\star$. If
$\dim\mathcal M=2g$, an even rational logarithm forces $Xc\in W$,
$Yc=0$, hence $c=0$ and global divisibility by~\eqref{eq:splitglobal}.
As in Proposition~\ref{logrestriction} any nonzero rational
logarithm then has normalized direction in $\mathcal V$.
This holds even for any nonzero vector in the $\mathbb Q_2$-span
of such logarithms. Multiply by a power of two to make the coefficients
integral, approximate them by integers, and use local constancy of
the normalized direction away from zero. The same conclusion holds
on the second quotient if $\dim\mathcal M^\star=2g$.
\end{proof}

\subsubsection*{Finite tests}
\begin{proposition}[Finite rank and membership tests, computer-assisted]\label{r6:rank}
For $r\in\mathcal P$ use the first $g$ independent $X_H$ as in
the original calculation, skipping $H$ dividing $FF'$.
The following assertions hold for $u=(1,\ldots,1)$ and $e_*=e_{g-1}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Conditions~\eqref{eq:joint} hold and $\dim\mathcal M^\star=2g$.
For $r\ne31$, $\dim\mathcal M=2g$ and~\eqref{eq:planes} holds.
\item $e_*\in\mathcal V^\star$, $e_{g-2}\notin\mathcal V^\star$.
For $r\ne23,31$, $e_0\notin\mathcal V^\star$.
When $F'(1)=1$ we have
$\mathcal V^\star\cap\langle u,e_{g-2}\rangle=0$.
\item For each $H$ encoded by $2,3,11,13$, $H\nmid F$.
If $H\mid F'$ then $H\nmid\Delta_f$.
Otherwise $X_H\notin W_{\rm pos}$.
Exactly $40$ indices give $F'(1)=0$.
\end{enumerate}
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r6:rank}]
For (a), eliminate first the sign generators of $S$ with zero
labels and then the sign columns of $A$ labelled by the columns of
$D_0$. Every zero remainder contributes a label to $W$. These
relations give a basis of $A^{-1}S$ before applying $D_0$,
since each has a distinct last unit and the generators of $S$
are independent. Repeat with $S^\star$ and the zero space. Test
(b) by appending $(0,v)$ to the spanning columns and measuring
the rank gain, as for~\eqref{eq:planes}. Test (c) uses binary
division and a one-column rank gain. The file \path{companion.csv}
records the computation.
\end{proof}

\begin{lemma}\label{l:sing}
For every prime $r\equiv3\bmod4$, $r\ge7$, one has
$\gcd(F',\Delta_f)=1$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{l:sing}]
A root $a$ of $F'$ is nonzero since $F'(0)=1$.
Over $\overline{\mathbb F}_2$ write $a=x/(x-1)^2$ with
$x\ne0,1$. Differentiating
$F(x/(x-1)^2)=(x^r-1)/(x-1)^r$ gives $x^{r-1}=1$
since the inner derivative is nonzero. Lift $x$ to its
Teichm\"uller representative $\xi$ in an unramified extension.
Then $\xi^{r-1}=1$ and for $U=\xi/(\xi-1)^2$,
\[
             f(U)=\frac{1}{r(\xi-1)^{r-1}} .
\]
This is a unit with $\lambda(f(U))=\lambda(1/r)=1$.
As $F'(a)=0$, the Frobenius identity gives
$\Delta_f(a)=D(f(U))=F(a)^2\ne0$.
\end{proof}

The differentiation also gives $F'(1)=0$ exactly when
$3\mid r-1$, since $x/(x-1)^2=1$ corresponds to the primitive
cube roots in characteristic two. Thus the $40$ stationary
indices can be recognized by congruence alone.

\subsubsection*{The extra comparison at index 31}

\begin{proposition}[Exceptional rank at index 31]\label{r6:coset}
For $r=31$, the first quotient satisfies the two plane exclusions
for the normalized logarithm of every rational class of nonzero
logarithm, even though $\dim\mathcal M<2g$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r6:coset}]
Binary polynomials and vectors are encoded with the constant or first
coordinate in the least significant bit. Here $g=7$, $F=32907$,
$(F_1,F_2,F_3)=(37,41,47)$. The data are
\[
\begin{array}{c|rrrrrrr}
H&2&11&13&25&31&55&61\\ \hline
X_H&24678&27504&12494&24552&24014&15070&9608\\
Y_H&1&39&57&94&74&95&121\\
W_j&16660&5674&21358&4&21764&5690&18046
\end{array}
\]
The $W_j$ are ordered by increasing $j$, independently of $H$.
The ranks of $W,X,Y,[W\ X]$ are $7,7,5,13$, respectively.
The intersection $W\cap\operatorname{im}X$ is generated
by $1360=W_2+W_5+W_7$, and $1+Z^{-2}\notin W$.
Here $W_j$ denotes the column lifting the final $2j$ negative
signs, uniquely defined since the signature defect is zero.
The full-rank test on $\mathcal M$ fails here.

Let $P\in J(\mathbb Q)$ be indivisible by two. By~\eqref{eq:splitglobal} and the intersection above, its Kummer image
comes from the unique unit class for $1360$, represented by
$u_0=\prod_{l\in\{1,2,5,6,7,8,9,11\}}e_l^+$.
Factor $f=A C$ over $\mathbb Z_2$ with $A\bmod2=F_2$, where $F_2$ is
the middle factor encoded by $41$. Let $T_0$ be the sum of the
Weierstrass classes for roots of $A$. This local $2$-torsion class has
Kummer coordinates $-A(\theta)$ on the other factors and $C(\theta)$
on the middle factor. Indeed the product over the five roots of $A$
gives the first formula. On the middle factor use instead the ten
complementary roots, since the total divisor class is zero. Evaluation
away from a given root follows by continuity of its Kummer coordinate.

For verification, the coefficient lists in ascending order modulo eight are
\[
\begin{aligned}
 u_0&=(5,2,3,3,3,2,7,1,1,1,1,2,2,4,5),\\
 A&=(7,0,0,5,6,1),\qquad C=(1,7,2,0,7,3,7,0,3,2,1).
\end{aligned}
\]
In the first line the variable is $\theta$. For each lifted factor let
$q_\nu=u_0\delta(T_0)_\nu$ using the representatives just given.
Let $s_\nu$ be the binary lift of $\sqrt{\bar q_\nu}$.
All $q_\nu-s_\nu^2$ vanish modulo four. The table records
$w_\nu=(q_\nu-s_\nu^2)/(4s_\nu^2)\bmod2$, using coefficient lists for
$q_\nu$ and binary codes for the next two columns.
\[
\begin{array}{c|c|r|r|r}
 F_\nu&q_\nu\bmod8&s_\nu&w_\nu&\operatorname{Tr}w_\nu\\\hline
 37&(1,4,2,4,5)&5&18&0\\
 41&(5,6,3,2,5)&7&5&1\\
 47&(5,5,7,6,4)&28&5&1
\end{array}
\]
Thus $\kappa(P-T_0)=0$ and its bits have code $6$. For $H=11$
the choices $c=1,a$ in (S4)--(S5) yield respectively
$(B,\mathcal L/2\bmod2)=(3,105),(5,116)$. These two classes complete the
local basis. Their sum is therefore $P-T_0$ modulo twice the local
group. As $\mathcal L(T_0)=0$,
\[
 \mathcal L(P)/2\bmod2\ \in\ 29+\operatorname{im}Y,\qquad 29=105\mathbin{\mathrm{xor}}116.
\]
For each $v=0,1,32,64,65,96$ the matrix $[Y\ \ 29+v]$
has rank six over the binary field. Thus the coset misses
zero and both forbidden planes of~\eqref{eq:planes}. Every rational
class with nonzero logarithm is a power of two times an indivisible
one, since the minimum finite valuation drops by one at each
division and all local logarithms are integral. For an indivisible
class this valuation is exactly one by the coset calculation.
Hence the two planes are still forbidden for normalized rational
logarithms on the first quotient at $31$.
\end{proof}

\subsubsection*{Removing the known direction on the second quotient}
Use the parameter $t=T^g/B$ at infinity. Write $L(t)$ for the
logarithm of the Abel image and $t_0$ for the parameter of $Q_0$,
so $v_2(t_0)=1$. Define a projection by
\[
 \pi(z)=z-z_{g-1}\frac{L(t_0)}{L_{g-1}(t_0)} .
\]
\begin{lemma}[Projection at infinity]\label{r6:project}
The map $\pi$ preserves integral vectors and reduces to deletion of the last
coordinate, with a zero in that position. For $t\in2\mathbb Z_2$
with $t\ne0,\pm t_0$, the vector $\pi(L(t))$ is nonzero and has
normalized direction $e_{g-2}$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:project}]
By the integral expansions
at infinity in Theorem~\ref{test},
\[
 \frac{L_{g-1-j}(t)}{L_{g-1}(t)}
 = R_j(t^2),\qquad
 R_j(w)\in\frac{w^j}{2j+1}+w^{j+1}\mathbb Z_2[[w]]
 \quad (1\le j<g),
\]
where the last expression specifies the leading term. The divided difference at $t^2,t_0^2$ is a unit
for $j=1$ and even for $j>1$. Multiplying back by
$L_{g-1}(t)(t^2-t_0^2)$ proves the claim. In particular the
infinity disc contains only $\infty,\pm Q_0$ among rational
points of $C^\star$. Indeed the projection subtracts a rational
logarithm times a scalar in $\mathbb Q_2$. A nonzero projected
vector would have normalized direction in $\mathcal V^\star$ by
Lemma~\ref{r6:span}, contrary to Proposition~\ref{r6:rank}(b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:two}]
For rational points on the two quotient curves the only finite
residues of the horizontal coordinate are zero and one.
At zero the logarithm reduces to $e_0$ by Lemma~\ref{logcols}.
At one, (c) excludes a singular residue by applying $D$ to the
equation as in Theorem~\ref{th:cubic}. A smooth residue gives
direction $u$, forbidden on $C^\star$. On $C$ the infinity
disc contains only $\infty$ by the tangent calculation and the
two forbidden planes. This proves both rational-point lists and
also shows that the only possible additional points on $C$ have
$U\equiv1\bmod2$, those on $C^\star$ have $T\equiv0\bmod2$.
All such additional points have $U<-1/4$ or $T<-1/(4r)$,
respectively. Otherwise the Kummer representative is totally
positive, whereas its column $X_H$ for $H$ encoded by $3$ or
$2$, respectively, lies outside $W_{\rm pos}$ by (c).

A rational point on $D_r$ has $x=1$ or gives a point in the
infinity disc on $C$ by Theorem~\ref{dyadic}. Thus $x=1$.
For a point of degree two or three with rational $x$ the assertion
is immediate from the defining equation. Hence take $x$ irrational,
so $x$ generates the field of the point, $x\ne0,\pm1$ and $y\ne0$.
As in Theorem~\ref{th:cubic}, trace the Abel images on $C$.
The Kummer representative is totally positive. A residue of $x$
of order seven would give one unramified cubic orbit with
horizontal residues of degree three. In the singular case (c)
rules it out via $D$. In the smooth case its trace has column
$X_H$ for $H$ encoded by $11$ or $13$, contradicting (c).

A residue of $x$ of order three gives an unramified pair over
$\bar U=1$ and requires $F'(1)=1$ by (c). Its two contributions
to the logarithm modulo two cancel. The other possible reductions
give $\bar U=0$ or the infinity disc. The multiplicity over zero
must be even, since otherwise the logarithm of the trace reduces
to the forbidden $e_0$. Here the reduction calculation, also for
ramified points, is exactly that of Theorem~\ref{th:cubic}.
If there is no pair over one, the proof there applies from the
odd-moment step onwards. It uses only the two forbidden planes
and excludes degree three. For degree two it gives the plus sign
in (ii).

Suppose there is a pair over one. Pass to $C^\star$ and trace
there. The pair has $\bar T=\bar B=1$. Its sum of logarithms
$z$ is zero if $s=B_1+B_2=0$, in which case $T_1=T_2$
by the implicit function theorem. Otherwise $s\in2\mathbb Z_2$
is nonzero, and the argument integrating from $-B_2$ to $B_1$
in Theorem~\ref{th:cubic} gives $z/s\equiv u\bmod2$.
In degree two this is impossible by (b). Thus $s=0$ and
$T_1=T_2$ forces $x_2=1/x_1$ since the two coordinates are
distinct. The equation $B_2=-B_1$ gives the minus sign in (i).

In degree three the remaining point is defined over $\mathbb Q_2$
and has $\bar x=1$, putting its image in the infinity disc on
$C^\star$. Its parameter $t$ is nonzero and differs from
$\pm t_0$, since
\[
 T(x)-T(1)=\frac{(x-1)^2}{4r(x+1)^2}\ne0
\]
and $1/T$ depends only on $t^2$. The projected trace
$\pi(z+L(t))$ is in the $\mathbb Q_2$-span of rational logarithms.
Its infinity contribution has direction $e_{g-2}$ and its other
contribution, if nonzero, has direction $u+e_*$. The two directions
are independent. The normalized sum therefore gives a nonzero
vector in their span. This contradicts (b), since
$e_*\in\mathcal V^\star$. Thus there are no cubic points.

In (i) the original quotient point is rational, since $d$ is
odd. In (ii) the second quotient point is rational, and cannot
be $\infty,\pm Q_0$ since $x\ne\pm1$. Hence (ii) requires
$r=23,31$ and $\bar T=0$, giving the stated inverse residues.
In each case the strict real inequalities proved above exclude
real $x$, since $U(x)\ge-1/4$ and $T(x)\ge-1/(4r)$ for real
$x\ne\pm1$. This proves the quadratic assertions. The cubic
field assertion follows since such a field has no quadratic
subfield.
\end{proof}
In particular the square exclusions of Corollary~\ref{binary}
extend to every $r\in\mathcal P$ and to arbitrary $A,B$ in any cubic
number field under the same nonvanishing and distinctness conditions,
by dividing by $B^{r-1}$. The same proof works over real quadratic
fields provided $A/B$ is irrational.

\subsection{Odd-degree fields with specified dyadic splitting}
For $r\in\mathcal P$ let $\mathcal U=\mathcal V$ on the first
quotient, except that $\mathcal U=29+\operatorname{im}Y$ at $31$.
Every normalized direction of a rational logarithm belongs to
$\mathcal U$. Define $s$ to be the largest integer at most $g$
for which the last $s$ coordinate space contains no nonzero element
of $\mathcal U$. Define $q$ to be the largest integer at most $s$
such that for every $h\ge0$, $j\ge1$, $h+j\le q$, the space of
the first $h$ and last $j$ coordinates contains no nonzero element
of $\mathcal U$. By the plane tests $s\ge q\ge2$.
Let $k$ be the least positive integer with $2^k\equiv\pm1\bmod r$,
the common degree of the irreducible factors of $F$.

\begin{lemma}\label{l:mixed}
Let $(U_i,V_i)$ be a Galois-stable multiset over $\mathbb Q_2$
of $2h$ points of $C$ reducing to $(0,1)$, with $1\le h\le g$.
The sum of their Abel logarithms is zero precisely when the
multiset is invariant under the hyperelliptic involution.
Otherwise its normalized reduction is supported on
$e_0,\ldots,e_{h-1}$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{l:mixed}]
On this disc the equation $f(U)=1+W$ has a unique solution
$U=U(W)$ reducing to zero, where $W=V^2-1$.
Indeed $F'(0)=F(0)=1$, so Hensel lifting at $W=0$
and formal implicit solution give $U(W)\in\mathbb Z_2[[W]]$.
Modulo two it starts with $W$. Write
\[
 \frac{U(W)^j}{f'(U(W))}
    =\sum_{k\ge0}c_{jk} W^k,\qquad c_{jk}\in\mathbb Z_2 .
\]
Then $c_{jk}$ is even for $k<j$ and $c_{jj}$ is odd.
The odd polynomial primitives
\[
 B_k(V)=\sum_{n=0}^k(-1)^{k-n}\binom{k}{n}
             \frac{V^{2n+1}}{2n+1}
\]
have integral coefficients and derivative $(V^2-1)^k$.
They tend to zero throughout the disc. In fact
$B_k(1)=(-1)^k 2^k k!/(1\cdot3\cdots(2k+1))$
by integration by parts, and $B_k(V)-B_k(1)$ is divisible
in $\mathbb Z_2[V]$ by $(V-1)^{k+1}$.
Thus $\sum_{k\ge0} c_{jk} B_k(V)$ gives the $j$th logarithm.
Its differences are the disc integrals of $\omega_j$,
also over ramified extensions as in Theorem~\ref{th:cubic}.
The additive constant vanishes because both functions are odd
in $V$ and the disc is invariant under negation.

Set $P(T)=\prod_i(1-V_iT)=1+\sum_{\ell=1}^{2h}d_\ell T^\ell$
and $s_\ell=\sum_i V_i^\ell$. These coefficients and sums are in
$\mathbb Z_2$ by Galois stability. We have
$P(T)\equiv(1+T^2)^h\bmod2$ and $s_\ell\in2\mathbb Z_2$ for
all $\ell\ge1$. If $P$ is even, the $V_i$ pair under negation,
hence so do the points by uniqueness of $U(W)$.
Their logarithms cancel.

Otherwise let $a=\min_{\ell\ {\rm odd}} v_2(d_\ell)\ge1$ and
$Q(Z)=\sum_{n=0}^{h-1}\overline{2^{-a}d_{2n+1}}Z^n$.
This is nonzero. In $P\sum_{\ell\ge1}s_\ell T^\ell=-TP'$
take the odd part. The odd part of $P$ times the series of
positive even power sums vanishes modulo $2^{a+1}$.
The even part of $P$ has constant coefficient one, so each
odd power sum is divisible by $2^a$. Dividing the odd part
by $2^aT$, reducing modulo two and putting $Z=T^2$ gives
\[
 p_n=\overline{2^{-a}s_{2n+1}},\qquad
 \sum_{n\ge0} p_n Z^n=\frac{Q(Z)}{(1+Z)^h}.
\]
Consequently each $\sum_i B_k(V_i)$ is in $2^a\mathbb Z_2$.
Its quotient by $2^a$ reduces to
$b_k=\sum_{n=0}^k\binom kn p_n$ since the denominators are odd.
Using $\sum_{k\ge n}\binom kn Z^k=Z^n/(1-Z)^{n+1}$ gives
\[
 \sum_{k\ge0} b_k Z^k
  =\frac1{1+Z}\sum_{n\ge0}p_n\left(\frac Z{1+Z}\right)^n
  =(1+Z)^{h-1} Q\left(\frac Z{1+Z}\right).
\]
This is a nonzero polynomial of degree at most $h-1$.
Let $k_0<h$ be its degree. The logarithm sum divided by $2^a$
therefore has $j$th residue
$\sum_{k=0}^{k_0}\bar c_{jk}b_k$.
It is one at $j=k_0$ and zero for $j>k_0$, proving the claim.
\end{proof}

\begin{theorem}\label{th:oddfields}
Let $E$ be a number field of odd degree $b$, and $r\in\mathcal P$.
Then $D_r(E)=\{(1,\pm1)\}$ under any of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The prime two is totally ramified in $E$ and $b\le2s-1$.
\item Every prime of $E$ above two has residue degree one and $b\le2q-1$.
\item The prime two is inert in $E$, $b\le\min(g,k-1,2s-1)$ and
$\ker A=0$ in the signature test.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:oddfields}]
Suppose $x\ne1$. None of $x=0,-1$ or $y=0$ is possible by odd
degree. Use the $b$ embeddings of $E$, allowing repeated conjugates.
The trace of the Abel images on $C$ is rational with totally positive
Kummer representative, as before. If every image lies in the infinity
disc, Lemma~\ref{l:oddmom} gives a contradiction. Indeed none of
the $b$ parameters is zero, so an odd multiset cannot pair under
negation, and the direction is supported on the last
$(b+1)/2\le s$ coordinates.

In (i) the only other possibility is that all images reduce to
$\bar U=0$. Their sum of logarithms has reduction $e_0$ by oddness,
which is forbidden. In (ii) let $m$ count the images over zero.
If $m$ is odd we have the same contradiction. Otherwise put $m=2h$,
so there are $b-2h$ images in the infinity disc. Both groups are
Galois-stable locally. When $h=0$ the infinity argument above suffices. The second group has nonzero logarithmic
sum supported after normalization on the last $j=(b-2h+1)/2$
coordinates. By Lemma~\ref{l:mixed}, if the first sum is nonzero
its normalized direction uses only the first $h$ coordinates.
These supports are disjoint and $h+j\le q$, so even equal
valuations cannot produce cancellation. This contradicts the
definition of $q$.

In (iii) all $U$ are integral if the infinity case does not apply.
Lemma~\ref{l:sing} gives $\gcd(F',\Delta_f)=1$ for each $r\in\mathcal P$.
Thus there is no singular residue by the unramified calculation with
$D$. Since $b<k$, no residue is a root of $F$. The distinct
horizontal residues form one orbit, repeated an odd number of times.
The displayed finite-disc reduction in the proof of
Theorem~\ref{th:cubic} gives a nonzero sum by Vandermonde, as
there are at most $g$ distinct residues. On the other hand the trace
class has $\kappa$ in $W_{\rm pos}=0$, hence is globally divisible
by two by~\eqref{eq:splitglobal}. Its logarithm must be even.
\end{proof}

The bounds are finite linear algebra. Insert last-coordinate columns
$(0,e_{g-j})$ in order of increasing $j$ until rank fails to rise.
For $q$ repeat after inserting the first $h$ coordinate columns,
requiring independence of the whole added set. At $31$ directly test
the $32$ masks in the coset. Euclidean division verifies the polynomial
gcd. Some values of the parameters are
\[
\begin{array}{r|rrrr}
r&g&k&s&q\\\hline
19&4&9&2&2\\
23&5&11&3&3\\
31&7&5&2&2\\
43&10&7&5&3\\
647&161&323&155&121\\
863&215&431&209&202\\
991&247&495&240&232\\
1019&254&509&191&127
\end{array}
\]
For example at $991$ case (i) covers odd degrees through $479$,
case (ii) there covers odd degrees through $463$, and at $1019$ case (iii) covers odd degrees through $253$.
These bounds concern the specified splitting behaviour only.

\begin{corollary}\label{cor:primitive}
Let $r\in\mathcal P$. If $E$ has no proper intermediate field,
$2<[E:\mathbb Q]\le2q-1$ and every dyadic residue field is
$\mathbb F_2$, then $D_r(E)=\{(1,\pm1)\}$ also in even degree.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:primitive}]
Suppose a nonrational point exists in even degree $b$. Its
$x$ coordinate generates $E$, since a rational $x$ could supply
at most a quadratic extension. Also $y\ne0$ since $b<r-1$.
As in case (ii), the finite count must be even, say $2h$.
Write $2j=b-2h$. If $j>0$ and $h>0$, the two logarithmic
sums must both vanish since $h+j\le q-1$ and their possible
directions have disjoint supports in a forbidden space. The same
argument applies to a single nonempty block, since for $j=0$
one can include a final coordinate in the test.
Lemmas~\ref{l:oddmom} and~\ref{l:mixed} now pair the images
by the hyperelliptic involution. A conjugate of the point must
therefore have coordinates $(x,-y)$ or $(1/x,y/x^d)$.
It lies in $E$ and is distinct. Hence it gives an automorphism
of $E$ of order two, with a proper intermediate fixed field, a
contradiction.
\end{proof}

\subsection{A further consequence for a ternary equation}
In a difference of powers, primes from the linear factor can also
occur in the cyclotomic factor. At a prime index the overlap consists
of at most one prime, and its multiplicity in the cyclotomic factor
is known. This observation allows a variable coefficient.

\begin{corollary}\label{ternary}
Let $r\in\mathcal R\cup\mathcal P$ and let $A,B$ be distinct coprime integers with
$B\ne0$ and $r\mid A-B$. If $c$ is a nonzero integer whose prime
divisors different from $r$ all divide $A-B$, then
$A^r-B^r=c z^2$ has no solution in integers $z$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{ternary}]
Set $F_r=(A^r-B^r)/(A-B)$. A prime dividing both $A-B$ and $F_r$
must divide $rB^{r-1}$ and is consequently $r$. The binomial expansion
at $A=B+(A-B)$ gives $v_r(F_r)=1$. Every other prime in $F_r$
would occur to even order by the given equation. As $F_r>0$,
$F_r/r$ would be a square, contrary to Corollary~\ref{binary} or Theorem~\ref{th:two}.
\end{proof}
The hypothesis on $c$ includes every signed power of $r$, and so also
$c=\pm1$. This consequence only concerns the branch $A\equiv B\bmod r$.

\section{The role of the Beal height estimates}
The square obstruction proved above comes from rational points.
For higher powers the relevant obstruction is a prime of order
exactly $r$ in the multiplicative group of a residue field. Such a
prime survives removal of both the linear factor and the central
prime $r$.

\begin{proof}[Proof of Theorem~\ref{cond}]
A prime of order $r$ from Hypothesis~\ref{H} divides neither $A-B$
nor $r$, since the order divides $\ell-1$. Its multiplicity survives
unchanged on dividing by $r(A-B)$. Hence the resulting integer cannot
be an $m$th power for $m\ge3$. For $m=2$ and $r\in\mathcal P$ use
Theorem~\ref{th:two}. In the case $\Phi_r(-q)$ use $A=q,B=-1$
and divide only by $q+1$. This excludes $m\ge3$. The signed form of
Ljunggren's square theorem~\cite{Ljunggren}, as given in~\cite[Proposition 12.2]{SY},
excludes $m=2$.
\end{proof}
In fact the prime just found shows that a value in the higher-power
branch has at least one prime divisor of multiplicity one or two even
when the other multiplicities are unrelated. In the normalized case
the division by $r$ is integral exactly when $A\equiv B\bmod r$,
by reduction of $F_r$ modulo $r$ for coprime $A,B$.

\subsection{Status of the classification}
For the first equation (10) of~\cite{SY}, the positive Nagell--Ljunggren
classification in~\cite[Corollary 8.2]{Beal} gives only
$\Phi_5(3)=11^2$ among prime indices $r\ge5$. Its other two positive
examples have indices $4$ and $3$. This input is separate from the
claim of a formal proof of Beal. For (11) the small indices are covered
by~\cite[Theorem 12.4]{SY}. Our use of that result concerns only its
stated integer range. For index $19$, \cite[Proposition 12.3]{SY}
already forces a putative proper power to be a square, so the new
square calculation suffices at that index without Hypothesis~\ref{H}.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{.20\linewidth}X>{\raggedright\arraybackslash}p{.27\linewidth}@{}}
\toprule
Equation in~\cite{SY} & Consequence & Remaining scope\\
\midrule
(5), (6) & Both excluded by Theorem~\ref{main}. & None.\\
(7)--(9) & The descent does not exclude the three $E_8$ factors. &
$\Phi_{15},\Phi_{20},\Phi_{30}$.\\
(10), linear & Only $\Phi_5(3)=11^2$ under~\cite[Corollary 8.2]{Beal}. &
Dependent on the positive classification.\\
(10), unitary & No squares by~\cite{SY}. Hypothesis~\ref{H} excludes
proper powers for $r\ge13$. & Odd exponents for $r=5,7,11$.\\
(11), both signs & No proper powers for $5\le r\le19$ by~\cite{SY}
and Theorem~\ref{main}. For $r\ge23$, Hypothesis~\ref{H} excludes all
exponents at least three. & Squares with prime $r\ge23$ outside
$\mathcal P$.\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{An alternative conditional reduction.}
For clarity, one can isolate a different external assertion from
Mih\u ailescu~\cite[Theorem 1]{Mih}. The specialization needed is the
nonexistence of
\[
 \frac{q^r+1}{q+1}=Z^t,\qquad q,Z>1,\qquad
       r\in\{5,7,11\},\quad t\ne r\text{ an odd prime}.
\]
This is obtained by taking the two bases to be $q$ and $1$, with
central exponent zero. They satisfy the required coprimality because
the quotient is $1\bmod q$. If this additional assertion is accepted,
each prime divisor of a residual odd exponent must be $r$. It then
suffices to exclude the diagonal equation $\Phi_r(-q)=Z^r$.
In particular $\Phi_{20}(q)=\Phi_5(-q^2)$ has the same conditional
reduction. We do not use the distinct-prime assertion to certify any
entry in the table. It would be incorrect to apply a theorem restricted
to positive bases in $\Phi_r(x)$ by simply replacing $x$ by $-q$.

\subsection{Large indices and radical degrees}
There is also an asymptotic consequence of the revised Article~III,
using the third field inequality of Alp\"oge, Anonymous and
Claude~\cite{AAC}. We state the precise consequence needed as a
separate input. For each $0<\beta<1$ and all sufficiently large $n$,
every algebraic $x\ne0$ of infinite multiplicative order with
$[\mathbb Q(x):\mathbb Q]\le n\exp(-(\log n)^\beta)$ has a prime
ideal $\mathfrak p$ in $K=\mathbb Q(x)$ at which $x$ is a unit
of residue order $n$ and $v_{\mathfrak p}(x^n-1)=1$.
This is the positive-weight conclusion of the moving-degree
theorem of~\cite{III}, with branch parameter one. The verification
record in~\cite{AAC} concerns the field input alone.

\begin{proposition}\label{p:degree}
Assume the preceding input and range. For a finite extension $E/K$,
suppose $c\in K^\times$ is supported at primes over divisors of $n$
or at primes at which $x$ is a unit of residue order less than $n$.
If $\Phi_n(x)=c y^m$ with $y\in E$ and $m\ge2$, then
$m\mid[E:K]$. In particular $T^m-\Phi_n(x)/c$ is irreducible
over $K$. For every sufficiently large prime $r$ in that range
an odd-degree extension of $\mathbb Q(x)$ cannot supply a square
root of either $\Phi_r(x)$ or $\Phi_r(x)/r$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{p:degree}]
The residue characteristic of $\mathfrak p$ cannot divide $n$
because $n$ divides the residue field size minus one.
No proper cyclotomic factor of $x^n-1$ vanishes there.
Consequently $v_{\mathfrak p}(\Phi_n(x)/c)=1$. At every
$\mathfrak P$ above $\mathfrak p$ the equality forces divisibility
of the ramification index by $m$. Sum the products of ramification
indices and residue degrees to obtain $m\mid[E:K]$.
Taking $E$ generated by one root proves irreducibility.
\end{proof}
The asymptotic threshold supplies no certificate at a specified
small index. In particular this argument does not settle the five
inconclusive indices of~\cite{PaperX}.

\section{Conclusions}
The normalized square equations at index $19$ reduce to a single
rational-point problem. The paired logarithm and Kummer calculation
also treats a collection of higher indices and gives the homogeneous
obstruction in Corollary~\ref{ternary}. For indices outside the
certificate, nontrivial local two-torsion or a failure of the circular
signature test can necessitate a different descent. The uniform
higher-power implication in Theorem~\ref{cond} depends on small
multiplicities. The independent square argument therefore complements
the Beal height method without extending its formal scope.

\section{Code and reproducibility}
The computational supplement~\cite{data} is identified by Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25250981}{10.5281/zenodo.25250981}.
Paths in this section are relative to \path{VIII/}. From the
archive root run \texttt{bash run.sh --check VIII} with Python
assertions enabled.

Theorem~\ref{dyadic}, Corollary~\ref{oddbranch} and the
single-pairing proof at $19$ do not require software. The full
list of primes and rank bounds uses the larger finite calculation.
The call \texttt{python3 certify.py 19} produces
the full index-$19$ calculation, including the sixteen binary
masks. With no argument \path{certify.py} checks all $87$ indices
and produces \path{rank_bounds.csv}. A numeric entry is a rank
upper bound. The other entries record the $23$ splitting failures
and $12$ signature failures. They are inconclusive.
The additional \path{dual.py} reconstructs the successful columns
using the same finite-field routines, solves the two dual systems
and checks every dot product before emitting \path{dual.csv}.
The solutions need not be unique. For example the program gives
$(496,13,496)$ at $19$, while the hand check takes
$v=10$ and $w=24$. The conclusions at the $52$ indices require
the global descent as well as these finite tests.

For Theorem~\ref{th:cubic}, \path{cubic.py} reads
\path{rank_bounds.csv}, imports the binary routines in \path{certify.py}
and checks~\eqref{eq:planes}--\eqref{eq:quadthrow}. The driver
compares all $50$ rows with \path{cubic.csv}. Its last column
indicates the $18$ unrestricted cases. The value $-1$ in the
rank-gain column at one records a singular class where the
unramified obstruction applies instead. The calculation at $19$
is given in the text. No enumeration of number fields is required.

For Theorem~\ref{th:two} run \texttt{python3 companion.py}
in \path{VIII/} and compare with \path{companion.csv}.
This imports \path{certify.py} and recomputes the two unit spaces,
the totally positive subspace, the paired ranks and the forbidden
directions. The first real embedding now uses the low bit, with
the corresponding change of the masks for the sign blocks.
An $X_H$ column marked $-1$ means the singular residue test applies.
At $31$ this script checks the six coset exclusions. To reproduce
the underlying modulo-eight table, from the archive root run
\texttt{python3 X/cyclic/check31.py} and compare with
\path{X/cyclic/check31.txt}. That calculation imports
\path{X/cyclic/finite.py} for binary arithmetic and the unit and
trace columns. The proof and numerical data are included here.

For Theorem~\ref{th:oddfields}, \path{degrees.py} imports
\path{companion.py} and \path{certify.py}. Run
\texttt{python3 degrees.py} in \path{VIII/} and compare with
\path{degrees.csv}. The script verifies the polynomial gcd,
computes $k,s,q$ and reports the three odd-degree bounds.
Zero in the inert column means that the full-signature condition
is unavailable. These are sufficient bounds with no optimality claim.

\section*{Use of artificial intelligence}
ChatGPT and Codex were used to locate references, develop and review
proofs, write and test verification scripts, and edit the exposition.

\end{document}